\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,fancyhdr,enumitem,array}
\usepackage[unicode,colorlinks=true,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{162F42}
\definecolor{green}{HTML}{00625A}
\definecolor{slate}{HTML}{495F70}
\hypersetup{urlcolor=green,linkcolor=green,citecolor=green,
pdftitle={Arithmeticity and transcendence of Calabi--Yau threefold attractors},
pdfauthor={Christopher D. Long},
pdfsubject={Moore's attractor conjectures. Paper I}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{hypothesis}{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\Pp}{\mathcal P_1}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\ad}{\mathrm{ad}}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\im}{im}

\setlist{leftmargin=1.7em,topsep=.3em,itemsep=.35em,parsep=0pt}
\title{Arithmeticity and transcendence of\\[2pt]Calabi--Yau threefold attractors}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{13 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
We study Moore's conjectures on the arithmeticity and special coordinates
of Calabi--Yau threefold attractors. Under point and relative period
comparison hypotheses, an attractor has a number-field model exactly
when its extreme Hodge plane is rational. An additional comparison at
varying scale gives finiteness of rank-two fibers on curves with full
symplectic monodromy. We prove a joint monodromy lemma for the mirror
quintic and use these comparisons to deduce algebraic independence of
its rank-one parameters over the union of the iterated period fields.
Consequently no fixed algebraic embedding of polarized moduli makes
all the mirror-quintic attractors algebraic, even if the embedding
has complex coefficients. For the mirror bicubic we use the rank-two splitting of
Chen and Scheidegger at $w=-1/5832$, inside the convergence disk.
We identify the adapted special coordinate by a real cycle and a Mellin
transform. Point comparison gives a dichotomy between an imaginary
quadratic coordinate and two algebraically independent periods. The
second case follows from a period orbit hypothesis, or from point
comparison together with arithmetic fixation. In that case the adapted
coordinate is transcendental.
\end{abstract}

\section{Two arithmetic questions}\label{sec:intro}

An integral charge can select a complex structure through its Hodge
decomposition. Does the resulting threefold have a number-field model?
Are its special coordinates algebraic? These questions are distinct even
when the entire extreme Hodge plane is defined over $\Q$.
A rational plane can contain a complex line whose slope is transcendental.

Let $X$ be a connected smooth projective polarized threefold over $\C$ with
$K_X\simeq\mathcal O_X$ and $h^{1,0}=h^{2,0}=0$. Write
\[
 V=H^3(X,\Q),\qquad L_X=H^{3,0}(X)\oplus H^{0,3}(X),\qquad
 r(X)=\dim_{\Q}(V\cap L_X).
\]
Let $Q$ be the cup pairing. We call $X$ an \emph{attractor} when
$r(X)>0$. For $v$ spanning $H^{3,0}$, a charge is a nonzero rational vector
of the form $av+\overline{av}$. Clearing denominators gives an integral charge.
We work with this classical cohomological equation
\cite[\S8.1]{Moore}. No assumption on the existence or degeneracies
of microscopic states enters the argument.

In Moore's terminology the weak conjectures concern rank two, and
the strong conjectures concern both ranks \cite[\S8.2, Remark 3]{Moore}.
Conjecture 8.2.2 asks for arithmeticity, including an embedding of
polarized moduli chosen independently of the charge. Conjecture 8.2.1
asks for algebraic projective special coordinates in
$\mathbf P^{h^{2,1}}$. These use half of a symplectic basis of cycles.
We distinguish this projection from the full projective period column
in $\mathbf P^{2h^{2,1}+1}$. In the one-parameter setting of
\cite[\S8.2, Remark 2]{Moore} the basis at large complex structure
is adapted to the monodromy filtration and we divide a single-logarithm
period by the invariant period. Sections~\ref{sec:joint}
and~\ref{sec:bicubic} explain what changes if the basis is arbitrary.
We take moduli embeddings to be algebraic.
For a fixed polarized moduli problem the embedding is uniform.
The number field can depend on the point. We leave open the existence of a common
field for every basin of a given marked charge
\cite[\S9.2]{Moore}.

\subsection{Results and dependencies}

Table~\ref{tab:main} lists sufficient hypotheses for the first proofs.
Section~\ref{sec:inputs} states the comparison hypotheses. We regard
the underlying comparison preprints as unverified inputs throughout.
The real sequence, joint monodromy lemma, analytic calculation of the
bicubic coordinate and two-prime image argument do not require them.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}p{.235\linewidth}p{.47\linewidth}p{.222\linewidth}@{}}
\toprule
\textbf{Question} & \textbf{Conclusion} & \textbf{Hypotheses}\\
\midrule
8.2.2, weak & One embedding works for every rank-two point. Each has a number-field model. & \ref{hyp:relative} over $k$\\
8.2.2, strong & No rank-one attractor has a number-field model. The mirror quintic also obstructs every fixed algebraic embedding. & \ref{hyp:point} for exclusion, \ref{hyp:point}--\ref{hyp:scale} for the example\\
Rank-two finiteness & Finitely many rank-two parameters on a curve over $k$ with full symplectic monodromy. & \ref{hyp:relative} over $k$ and \ref{hyp:scale}\\
8.2.1, rank one & A sequence on the real mirror quintic has algebraically independent special coordinates on a tail. & \ref{hyp:point}--\ref{hyp:scale}\\
8.2.1, rank two & The mirror bicubic has a transcendental special coordinate at a rational parameter. & \ref{hyp:orbit} and \cite{ChenScheidegger}\\
\bottomrule
\end{tabular}
\caption{Here $k=\Qbar$. Both coordinate assertions use bases adapted at
large complex structure. An arbitrary half-basis at a single lift
can give a zero ratio on the bicubic. Sections~\ref{sec:fixedline}--\ref{sec:shear}
give alternatives to the orbit hypothesis in the last row.}\label{tab:main}
\end{table}

Corollary~\ref{cor:reduced} gives a second route to the first theorem
and to finiteness. With comparison at varying scale for all the relevant
systems, an isolated solution forces the lifted comparison point to stay
fixed. Proposition~\ref{prop:tower} extends this argument to joint
independence by incorporating the periods used as coefficients one stage
at a time. For the two strong counterexamples it suffices to keep the Tate
entry fixed, as explained in Remark~\ref{rem:tate}. These reductions
bypass the general relative numerical theorem but retain its
underlying lifting hypothesis. In particular they do not give
independent evidence for that hypothesis.

Theorem~\ref{thm:arithmetic} treats an individual threefold.
A joint derivation on it and its conjugate separates the two intermediate
Hodge types. For the converse, the dimension lost by constraining a period
column forces the moving adjoint factor to be of Shimura type.
Corollary~\ref{cor:weak} gives the embedding statement.

\paragraph{Prior work.}
Moore credits Nori with deducing rank-two arithmeticity from the
Hodge conjecture \cite[\S3.6.3, item~2]{Moore2}. Candelas, de la Ossa,
Elmi and van Straten discuss the projector argument and suggest finiteness
in one parameter \cite[pp.~14--15]{CdOEvS}. Our descent argument uses a
period dimension bound. For variations of Gross type, Lam proves that
attractors are CM points \cite[Theorem~1.0.3]{Lam}. For the Hodge locus
of positive period dimension see \cite[Theorem~1.5 and \S5.5]{BKU}.
Theorem~\ref{thm:finite} treats curves with full
symplectic monodromy for any $h^{2,1}\ge1$. With several parameters
there can be positive-dimensional special loci, which we exclude from
the finiteness assertion. Lam and Tripathy obtained conditional
counterexamples to arithmeticity in higher dimensions
\cite[Theorem 1.1.3]{LamTripathy}. Their Question 1.1.5 concerns a
specific threefold family. Corollary~\ref{cor:double} gives a conditional
negative answer there.

On the mirror quintic the geometric step is to rule out a shared
monodromy factor for two distinct maps to the parameter line.
For the numerical search by Denef see \cite[\S3.6.3, item~3]{Moore2}.
The first nonzero analytic correction to a double logarithm detects
the parameter itself. This leads to Theorem~\ref{thm:joint}, which
controls arbitrary finite sets of rank-one parameters. In particular,
for any $s$ distinct indices sufficiently far out in our real sequence,
\[
 \trdeg_F F\big((z_m,f(z_m),\tau(z_m),W(z_m))_m\big)=4s.
\]
Here $F$ is the union of the iterated period fields, $f$ is the fundamental
period and $\tau,W$ are the normalized single- and triple-logarithm
periods in a rational basis. Theorem~\ref{thm:triples} supplies the precise
statement. The embedding argument then uses only the finite transcendence
degree of the field of coefficients of a single map.

B\"onisch, Klemm, Scheidegger and Zagier identified the bicubic
parameter numerically \cite[(1.3) and \S3.3]{BKSZ}. Theorem~\ref{thm:bicubic}
starts from the splitting proved by Chen and Scheidegger
\cite[Theorem~5.13]{ChenScheidegger}. Two Frobenius
traces already force the required connected image. To use it one
must also show that the \emph{specified} two rational cycles remain
independent on the extreme plane. The proof addresses these steps
separately. Proposition~\ref{prop:row} uses only a fixed-line test for the comparison step.
Propositions~\ref{prop:alternative} and~\ref{prop:fixation} instead
combine point comparison with a single arithmetic transport test.
Corollary~\ref{cor:paths} treats a larger coefficient field under a
correspondingly enlarged orbit hypothesis.

Recent results on the Hulek--Verrill attractor at $-1/7$ concern a
different family. Xiao and Wu study rational splitting and $31$-adic
uniqueness \cite[Theorems~2.1.1 and 2.2.1]{XW}. Pineda Montoya proposed a construction of the
correspondence for the middle types in Fu's conjecture
\cite[Conjecture~10.1]{Fu} and later withdrew the manuscript
\cite{PM} pending independent verification. Our bicubic argument concerns the projection
of two specified periods onto the extreme types.
% ---- inputs ----
\section{Comparison hypotheses}\label{sec:inputs}

Fix $k=\Qbar\subset\C$. In Betti and de Rham bases we write $c$ for the
\emph{Betti-to-de Rham} comparison. In particular, the Betti period column
of an algebraic three-form $\omega$ is $c^{-1}\omega$.
All cohomology is taken modulo torsion when an integral lattice is used.
The four labels below specify the inputs to individual proofs.
They separate consequences of the same proposed comparison theory,
so we do not assert that the hypotheses are logically independent.

\begin{hypothesis}[Point comparison]\label{hyp:point}
For the simultaneous comparisons of $H^3(X)$ and $H^3(X^\iota)$
of a smooth projective threefold over $k$ and its complex conjugate, put
$M=\MT(H^3(X)\oplus H^3(X^\iota))$.
For every $A\in\Lie(M)_\C$ there is a $k$-derivation $D$ of $\C$ with
$c^{-1}D(c)=A$ on this direct sum, in rational Betti and
$k$-defined de Rham bases.
\end{hypothesis}

Here $\iota$ denotes complex conjugation. The notation $c$ in the
hypothesis refers to the joint, block diagonal comparison. This is the point case of the
derivation statement in \cite[Proposition 3.1]{LL}, with the passage to
cohomology subobjects explained there in the proof of Lemma 8.1.
It requires a single derivation on the field of joint entries.
A transcendence degree estimate for each block separately gives no control of
relations between the two blocks.

For an algebraically closed $E\subset\C$, write $E^+$ for the algebraic
closure in $\C$ of the field generated over $E$ by ordinary periods over $E$,
in the sense of \cite[\S1]{LL}. We use the matrix entries of
comparisons for rational mixed Nori motives, in rational Betti
and $E$-defined de Rham bases. Put
\[
  \mathcal P_0=k,\qquad \mathcal P_{j+1}=\mathcal P_j^+,\qquad
  F=\mathcal P_\infty=\bigcup_{j\ge0}\mathcal P_j .
\]
In particular $\Pp$ contains $2\pi i$, and $F$ is algebraically closed.
A polynomial relation over the union uses only finitely many coefficients.

\begin{hypothesis}[Relative comparison]\label{hyp:relative}
Let $E=\mathcal P_j$ and let $K/E$ be finitely generated in $\C$.
Consider a finite direct sum of the middle cohomologies used here
over $K$, with comparison $c$. Write $N$ for the Zariski closure
of geometric monodromy on a smooth model of $K/E$, using the
given embedding into $\C$ and shrinking to a smooth family. Set $B=E^+K$. Then
\[
                  \trdeg_{E^+} B(c)\ \ge\ \dim N .
\]
Here $N$ may be disconnected.
\end{hypothesis}

This isolates the lower bound in \cite[Theorem A]{LL}.
The estimate over $B$ consequently loses at most
$\trdeg_{E^+}B$ dimensions. Keeping this loss is essential when a base
parameter is transcendental even over the constant periods.

\paragraph{The comparison coset.}
We record separately why $cN_\C$ is defined over $B$ in the
application over $E=k$. This requires no transcendence inequality.
Following \cite[proof of Proposition~7.1]{LL}, choose by Chevalley's
theorem a rational line $\ell$ in a tensor construction on the Betti
space and its dual with stabilizer the \emph{full} monodromy closure
$N$. On a smooth open model over $k$ with algebraic frames the line
$\beta(y)=c(y)\ell$ is single valued. The Gauss--Manin connection is
regular singular. Its rank-one subsystem and the inclusion algebraize
by regular singular Riemann--Hilbert \cite[II, Theorems~5.9 and 7.9]{DeligneRS}.

The graph of $\beta$ has a Zariski dense set of $\Pp$-points, since
the $k$-points of the smooth base are analytically dense and their
comparison entries are in $\Pp$. On affine charts expand the coefficients
of each equation of the graph in a basis of their span over $\Pp$.
Each component equation vanishes on this dense set and hence on the
graph. Thus the graph descends to $\Pp$. Its projection is still an
isomorphism by faithfully flat descent, so $\beta$ is defined over
$\Pp$ even at points special over $\Pp$. At our point $x$ the equation
$\sigma\ell=\beta(x)$ over $B$ cuts out $cN_\C$. Only the identity
component contributes to the tangent at $c$.

\paragraph{Conventions for the varying scale.}
We specify the part of \cite[\S\S6--7]{EZP} used here. Fix the
family, its path-geometric presentation, a separate Tate line,
level-four cover and sector markings. Work in closed affine coordinates
over $k$ for the base and the frame space, including inverse matrices
and the inverses of local boundary equations. Write
$p=(x,c(x))$ for a comparison graph point. With $\sigma$ the variable
Betti-to-de Rham frame put
\[
 \Omega=\sigma^{-1}\nabla\sigma
       =\sigma^{-1}(d\sigma+\mathcal A\sigma),
\]
where $\nabla=d+\mathcal A$ acts columnwise. The form is algebraic.
It vanishes along the graph by horizontality. The tangent space in
the next hypothesis is that of an \emph{algebraic locus} in the
frame space, where $\sigma$ can move independently of the base.

Use an ordinary countably saturated ultrapower, any infinite positive
integer $u$ and precision exponent $g=4$. Internal statements about
algebraic varieties and linear maps are read componentwise. A
subpower bound $u^{o(1)}$ means at most $u^\epsilon$ for every
standard rational $\epsilon>0$. A low list of equations has subpower
length, degrees and absolute logarithmic coefficient heights, with
all coefficients in one number field of subpower degree. Heights are taken
on the coefficient vector with $1$ adjoined. A scalar
$a$ is moderate if $\log^+|a|\le u^{4+o(1)}$ and negligible if zero
or its inverse is not moderate. Residues identify moderate tuples
differing negligibly in every coordinate. A moderate tuple has
\emph{gap} if every low polynomial taking a negligible value on it
vanishes there.

We include the low-locus facts of \cite[\S\S7.4--7.5]{EZP} in the
following assumption. In particular the smallest relatively closed
low variety through a tuple exists and is irreducible, its
\emph{exact low locus}. In dimension zero its point has subpower degree
and logarithmic height. Representatives with gap of a given residue
exist and have the same exact low locus, the \emph{residue low locus}.
Low polynomial evaluation respects residues.

\begin{hypothesis}[Comparison at varying scale]\label{hyp:scale}
Use the preceding conventions and the following parts of
\cite[Theorem 7.6]{EZP} for the systems specified below.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At every infinite scale, on a low irreducible base locus, the generic rational Hodge vectors
in a fixed direct sum of tensor products and Tate twists have a basis
with subpower absolute numerators and denominators in the prescribed
marking at a smooth point.
\item For a moderate graph point $p$, let $Y,X_0$ be the residue low
loci of $p,x$ respectively. There exists a graph point $q$ with gap
\emph{of the same residue as $p$}, in the marking continued to the
slightly larger sector. Its exact low locus is $Y$, and
\[
       \Omega_q(T_qY)=\Lie(M_{X_0})_{\C},
\]
where $M_{X_0}$ is the generic Mumford--Tate group along $X_0$
in that marking. The equality here is internal.
\end{enumerate}
\end{hypothesis}

\paragraph{Scope of the assumption.}
The first proof of Theorem~\ref{thm:finite} uses (i) only at low
points for the endomorphism construction, and (ii) for the original
family after restriction and level. The alternative proof in
Corollary~\ref{cor:reduced} additionally uses (ii) on conjugate point
systems and smooth spreads. Proposition~\ref{prop:tower} needs (ii)
for each fixed finite joint system, including auxiliary cohomologies
when the full coefficient field is used. In each case the system
is fixed before choosing the scale. The proofs of
Hypotheses~\ref{hyp:point} and~\ref{hyp:relative} proposed in
\cite{LL} also use lifting and submersion. Neither varying-scale
assertion follows here from the relative numerical inequality.

\begin{hypothesis}[Period orbit]\label{hyp:orbit}
For the full $H^3$ of the specified number-field model of the mirror
bicubic and a Tate line, identify the connected Zariski closure of the
$2$-adic Galois image in a Betti marking with the scalar extension of a
group $G/\Q$. Assume such a rational form exists and that any polynomial
over $k$ vanishing at $c^{-1}$ vanishes on $G(\C)c^{-1}$.
For the enlarged coefficient field only, assume the same statement after
adjoining finitely many relative cohomologies
$H^1(\mathbb G_m,\{1,\alpha\})$ for algebraic $\alpha\ne0,1$,
and finitely many $H^1$ and $H^2$ of smooth projective varieties
over $k$, all taken over a common number field. The rational group
in this case is the one attached to the entire enlarged system.
\end{hypothesis}

This is the direction of the orbit inclusion in
\cite[Theorem 7.3 and \S8.1]{Orbit}. The assertion is about the entire
matrix in compatible realizations. Applying it to a pair of scalar periods
requires a separate check of the orbit under projection. A bound on
the transcendence degree of the whole matrix would not by itself
imply the asserted independence of two entries.
\paragraph{Dependence on arithmetic comparison.}
Two uniformity issues are relevant. The proof proposed for
\cite[Theorem~7.6(ii)]{EZP} uses more of part~(i) there than our
Hypothesis~\ref{hyp:scale}(i), including bounds on de Rham sections.
In the jet construction the number of distinct arithmetic evaluations
and the number of copies in a tensor array have different roles.
The estimates of \cite[\S\S11--13, 15--16]{EZP} must hold for
growing arrays. With $r$ binary choices the width can be $2^r$,
which need not be polynomial in the scale even for subpower $r$. A comparison proved
only at fixed array size would leave this step open.

For the orbit argument, the last step of \cite[Theorem~7.3]{Orbit}
uses a lower bound $\eta_0>0$ for the active length in the comparison
of a two-step flag. In the notation there, a quotient of dimension
$q$ on which the line survives would have size at most $(2R+3a)q$
and at least $(2R-3a)q+2\eta_0 n$. The jump $n>3aq/\eta_0$ must
be chosen with a bound valid for the ensuing experiment. Positivity
depending arbitrarily on $n$ would not suffice. For a fixed exponent
range \cite[Theorem~5.2]{Orbit} asserts uniformity in the grid range.
Both this construction
and the varying-scale argument use \cite{Adelic}. Our applications
assume the indicated conclusions throughout.

% ---- arithmetic ----
\section{Arithmeticity of an individual attractor}\label{sec:arithmetic}

\begin{theorem}\label{thm:arithmetic}
For a polarized Calabi--Yau threefold $X$ with $r(X)>0$,
\[
 X\text{ admits a polarized model over a number field}
 \quad\Longleftrightarrow\quad r(X)=2 .
\]
The forward implication assumes Hypothesis~\ref{hyp:point}. The reverse
implication assumes Hypothesis~\ref{hyp:relative} only at the ground
field $k=\Qbar$.
\end{theorem}

\subsection{A single charge at an algebraic fiber}

\begin{proof}[Proof of the forward implication]
Work over $k$ and let $X'$ be the complex conjugate variety. Topological
conjugation induces a rational isomorphism $j:V'\to V$ between the
Betti spaces which, extended \emph{linearly}, interchanges the Hodge
indices. For Betti-to-de Rham comparisons $c,c'$ and generators
$\omega,\omega'$ over $k$ of the two de Rham lines $F^3$, set
\[
 v=c^{-1}\omega,\qquad v'=(c')^{-1}\omega',\qquad w=jv'.
\]
Thus $v$ and $w$ span $H^{3,0}$ and $H^{0,3}$, respectively.
By Hypothesis~\ref{hyp:point}, for every
$(A,A')\in\Lie\MT(V\oplus V')_{\C}$ there is a single
$k$-derivation $D$ of $\C$ with
\[
 c^{-1}D(c)=A,\qquad (c')^{-1}D(c')=A',\qquad
 Dv=-Av,\qquad Dw=-jA'v'.
\]
This application of \cite[Proposition~3.1]{LL} can be made with affine
generators. A smooth very ample divisor $D_0$ on $X$ over $k$ has
$H^1(D_0,\Q)=0$ by weak Lefschetz. Gysin gives an injection of $V$
into $H^3(X\setminus D_0,\Q)$, the top cohomology of a smooth affine
threefold. Do the same for $X'$ and include the Tate summand. The
Mumford--Tate group of the joint system surjects onto $\MT(V\oplus V')$
by passage to the tensor subcategory generated by the subobject.
Lift a Lie element and restrict the differentiated comparisons using
the rational Betti and $k$-defined de Rham injections.

Write a nonzero rational charge as $\gamma=av+bw$. Both coefficients
are nonzero by reality. Differentiating and reducing modulo $L_X$ gives
\[
 aAv+bjA'v'\equiv0\pmod {L_X}.
\]
For a Lie element of type $(-1,1)$ the terms lie in $H^{2,1}$ and
$H^{1,2}$ respectively. For type $(-2,2)$ the two spaces interchange.
In either case both terms vanish. Every other degree takes $v$ into
$L_X$ or to zero. Projection of Lie algebras onto $\Lie\MT(V)_{\C}$
is surjective, so every element of the latter takes $v$ into $L_X$.
Conjugating this conclusion gives the same for $w$. No compatibility
of $D$ with complex conjugation was used.

The rational span of $\gamma$ and its iterated images under
$\Lie\MT(V)_{\Q}$ therefore complexifies into $L_X$. It is a
Mumford--Tate subrepresentation by connectedness, hence a Hodge
substructure. It contains both Hodge components of $\gamma$ after
complexification, and has dimension two.
\end{proof}

\subsection{Spreading the fiber and counting period equations}

\begin{lemma}\label{lem:hilbert}
There are a smooth integral quasi-projective $k$-variety $S$, a smooth
projective family over $S$ and a $k$-generic point $x\in S(\C)$ giving
$X$, with injective Kodaira--Spencer map at $x$. The relative
polarization can be taken to restrict to a very ample power of the
given one. If $\dim S=0$, the original polarized variety has a
number-field model.
\end{lemma}
\begin{proof}
Use a complete embedding by a very ample power of the polarization.
Among translates of its Hilbert point by $G_0=\operatorname{PGL}_{m+1}$
choose $x$ of minimal transcendence degree over $k$. Take a smooth open
$S$ of its $k$-closure in the Hilbert scheme, with the universal family,
shrinking about $x$ as needed. In particular smoothness, the two
Hodge-number vanishings and triviality of the canonical bundle hold
on this open. For the last condition one can use the evaluation map
from the pullback of the direct image of the relative canonical bundle,
which is an isomorphism on the selected fiber. Put $Y=\overline{G_0 S}$.
The differential of $G_0\times S\to Y$ is surjective over the smooth
locus at general points, hence at $(1,x)$ by equivariance and
$k$-genericity.

Suppose $T_xS$ meets the orbit tangent nontrivially. The same holds
on a nonempty $k$-open where the ranks are constant and the preceding
surjectivity holds. At a $k$-point there, cut $S$ by a $k$-hyperplane
transverse to a nonzero common tangent, obtaining $S'$ of smaller
dimension. The differential of $G_0\times S'\to Y$ is still surjective
there. Its constructible image contains a dense open. The closure of
its complement is a proper $G_0$-invariant closed subset over $k$.
It cannot contain $S$ and hence misses $x$. Thus a translate of $x$ lies
in $S'(\C)$, contrary to minimality.

By the normal sequence the kernel of Kodaira--Spencer consists of
embedded motions induced by $H^0(T_{\mathbf P^m}|_X)$. The Euler
sequence, completeness and $H^1(\mathcal O_X)=0$ identify these with
projective motions. This proves injectivity. If $x$ is algebraic then
the embedded fiber descends to $k$, and so does the original line
bundle since the Picard scheme is locally of finite type and discrete
by $H^1(\mathcal O_X)=0$. The finite defining data descend to a number field.
\end{proof}

In the next lemma $S$ can be any smooth integral $k$-base with such a
smooth projective family. Let $N$ denote the connected algebraic monodromy group
on $H^3$, and grade $\mathfrak n=\Lie N_{\C}$ at $x$ by writing
$\mathfrak n^j$ for type $(j,-j)$. This grading exists because $N$ is
normal in the generic Mumford--Tate group $G$ and lies in $G^{\rm der}$
\cite[Theorems~6.19 and 6.24]{Milne}. The Hodge homomorphism at $x$ belongs to
$G_{\R}$ since generic Hodge tensors persist in a local marking.

\begin{lemma}\label{lem:periodcost}
Assume Hypothesis~\ref{hyp:relative} over $k$. At a $k$-generic point
$x$ of rank two, for $0\ne v\in H^{3,0}(X_x)$ one has
\[
 \dim\mathfrak n^{-1}v+\dim\mathfrak n^{-2}v\leq\dim S.
\]
In particular, full symplectic monodromy requires $\dim S\ge 2h^{2,1}$.
\end{lemma}
\begin{proof}
Set $K=k(x)$ and $B=\Pp K$. For the comparison $c$ at $x$, the
relative hypothesis gives
\[
 \trdeg_B B(c)\ge \dim N-\trdeg_{\Pp} B\ge \dim N-\dim S .
\]
Let $N_{\rm full}$ denote the full monodromy closure, so
$N=N_{\rm full}^{\circ}$. By Section~\ref{sec:inputs} the coset
$cN_{{\rm full},\C}$ is defined over $B$. Its tangent at $c$
consists of $cA$ for $A\in\mathfrak n$. Choose a generator $\omega$ of $F^3$ over
$K$ and scale $v=c^{-1}\omega$. The constraint
$\sigma^{-1}\omega\in L_{X_x}$ on a variable comparison $\sigma$
is defined over $B$ since the plane is rational. Its differential
takes $cA$ to $-Av\bmod L_{X_x}$, of rank
$\dim\mathfrak n^{-1}v+\dim\mathfrak n^{-2}v$ by the Hodge grading.
The $B$-locus of $c$ is contained in the constraint locus. Its
dimension is at most the tangent dimension of the latter at $c$,
giving the inequality. For full symplectic monodromy the tangent
action on $v$ fills $V_{\C}$ by transitivity on nonzero vectors.
\end{proof}

\subsection{The varying adjoint factor}

\begin{proof}[Proof of the reverse implication of Theorem~\ref{thm:arithmetic}]
Use Lemma~\ref{lem:hilbert} and suppose $d=\dim S>0$.
After a finite cover the complementary period factor to $N$ is
constant by the fixed part theorem
\cite[\S10, (10.2)--(10.4)]{KerrPearlstein}.
Contraction with $v$ identifies the Kodaira--Spencer directions with
a $d$-dimensional subspace of $H^{2,1}$. By horizontality, in the
moving factor they come from $\mathfrak n^{-1}v$. Thus
\[
 d\leq\dim\mathfrak n^{-1}v
 \leq\dim\mathfrak n^{-1}v+\dim\mathfrak n^{-2}v\leq d
\]
by Lemma~\ref{lem:periodcost}. In particular $\mathfrak n^{-2}v=0$.
The only other possible block of a degree $-2$ element, from $H^{2,1}$
to $H^{0,3}$, is dual up to sign to the vanishing block by the
infinitesimal symplectic condition. Hence $\mathfrak n^{-2}=0$.
Choose $U\in\mathfrak n^{-1}$ with $Uv\ne0$. If
$0\ne Z\in\mathfrak n^{-3}$, then $Zv$ is a nonzero multiple of
$\bar v$. This gives $[\bar U,Z]v=\bar UZv\ne0$, a contradiction.
Conjugation leaves only degrees $-1,0,1$.

The factor $N^{\ad}$ of $G^{\ad}$ with the projected Hodge
homomorphism now defines an adjoint Shimura datum. Indeed the
adjoint Hodge types just obtained are constant on the generic
Mumford--Tate domain, the polarization supplies the Cartan involution,
and no rational simple factor has trivial generic Hodge projection by
minimality of $G$. The period map projects holomorphically to the
varying domain $D_N$ by the domain product decomposition. Its
monodromy preserves a lattice in the adjoint representation, obtained
by intersecting $\Lie N$ with integral endomorphisms in a Betti
marking. After taking connected finite \'etale covers we may therefore
work at neat congruence level and obtain
\[
 f:S_{\C}\longrightarrow \Gamma\backslash D_N
\]
with Zariski dense projected monodromy. The covers descend to $k$ by
invariance of finite \'etale covers under algebraically closed field
extension in characteristic zero. A lift of $x$ is still $k$-generic.
Use the canonical $k$-model of the target and of its special
subvarieties \cite[Introduction and \S2]{Orr}. Borel algebraicity
\cite[Theorem~4.3]{Milne} makes $f$ algebraic.

We justify descent of $f$ separately. By finite presentation spread
$f$ to a $k$-morphism $S\times T\to \Gamma\backslash D_N$ with $T$
smooth connected quasi-projective over $k$ and with one complex
fiber equal to $f$. The universal cover of the target is the bounded
symmetric domain $D_N$, with deck group $\Gamma$ at the chosen neat
level. Indeed the kernel of the action is contained in a compact
point stabilizer, so it is finite in the discrete group and trivial
by neatness. The two fundamental group images commute. The image of
$\pi_1(S)$ is Zariski dense in the centerless group $N^{\ad}$, so
the image of $\pi_1(T)$ is trivial. Each slice on $T$ consequently
lifts holomorphically to $D_N$. Its bounded coordinate functions
extend over a smooth projective compactification by removable
singularities, hence are constant. Specialize at a $k$-point of $T$
to obtain $f$ over $k$.

Finally write $\Lie G_{\C}=\mathfrak n\oplus\mathfrak c$ as commuting
ideals with $\mathfrak c$ the kernel of projection to $\Lie N^{\ad}_{\C}$.
If $\MT(V_x)$ projected onto $N^{\ad}$, lift $U$ to an element
$U+C$ of its Lie algebra of type $(-1,1)$, with $C\in\mathfrak c$.
This lift exists by compatibility with the Hodge grading.
The rational plane is a Hodge substructure, so $(U+C)v=0$.
Since $\bar Uv=0$ and $[\bar U,C]=0$, one obtains
$\bar U Uv=0$ and therefore
\[
 Q(Uv,\overline{Uv})=-Q(\bar U Uv,\bar v)=0 .
\]
This contradicts definiteness on $H^{2,1}$, as all of $H^3$ is
primitive by $H^1(X,\Q)=0$. The projected point thus has proper
Mumford--Tate group. Its Shimura subdatum gives a proper special
subvariety through $f(x)$. Its inverse image is proper. Otherwise a very general
point of $S$ would have projected group inside one of countably many rational conjugates
of that proper subgroup, although the projected generic group is
$N^{\ad}$. This proper inverse image is defined over $k$ and contains
$x$. This contradicts $k$-genericity and proves $d=0$.
\end{proof}

\section{Finiteness for full symplectic monodromy}\label{sec:finite}

\begin{theorem}\label{thm:finite}
Let $S/k$ be smooth, integral and quasi-projective, carrying a smooth
projective family $\mathcal X\to S$ defined over $k$ with polarized
Calabi--Yau threefold fibers as in \S\ref{sec:intro}. Suppose
$n=h^{2,1}\ge1$ and the connected algebraic monodromy group
on $H^3$ is $\Sp_{2n+2}$.
Assume Hypotheses~\ref{hyp:relative} over $k$ and~\ref{hyp:scale}.
\begin{enumerate}
\item If $S$ is a curve, the rank-two parameters form a finite
subset of $S(k)$.
\item If the Kodaira--Spencer map is generically injective, there
is a nonempty $k$-open $S^0\subset S$ on which, outside the union
$E$ of proper special subvarieties of positive period dimension for
$H^3$ restricted to $S^0_\C$, the rank-two parameters form a finite subset of $S^0(k)$.
Here $E$ is proper and closed in $S^0_{\C}$.
\end{enumerate}
\end{theorem}

\begin{proof}
In the curve case a constant period map would force finite monodromy
by compactness of the stabilizer and integrality. Thus the
Kodaira--Spencer map is generically injective. A proper subvariety of
a curve has period dimension zero, and removing finitely many points
over $k$ does not affect the assertion. It suffices to prove part~2.

\paragraph{The open and its positive-dimensional subvarieties.}
Shrink to a smooth affine $k$-open $S^0$ where Kodaira--Spencer is
injective and $F^3_{\dR}$ has a nowhere vanishing algebraic generator
$\omega$. Put $d=\dim S^0\le n$. After further shrinking, a smooth
relative very ample divisor exists by Bertini on the generic fiber
and spreading. Restriction to its affine complement presents $H^3$
as a subobject of top affine cohomology, by the Gysin argument above.
The restriction maps are compatible in Betti, de Rham and \'etale
cohomology. Thus we have the path-geometric presentation with unit
anchor in \cite[Definition~6.7]{EZP}. Add a separate Tate line and
take the connected finite \'etale level cover trivializing the
lattice modulo four as in \cite[\S6]{EZP}. Write $S'$ for this cover.

The generic adjoint group on $S^0$ is simple, since the generic
Mumford--Tate group is contained in the symplectic similitude group
and contains $\Sp_{2n+2}$. Its level is three, as the symplectic
Lie algebra has a nonzero $(-3,3)$ part. Thus
\cite[Theorem~1.5 and discussion before Theorem~1.3]{BKU} gives the asserted proper closed subset $E$.
The single simple factor makes positive period dimension equivalent
to factorwise positive period dimension here.

Every positive-dimensional irreducible complex algebraic subvariety $Z$ of $S'$
meeting the complement of the inverse image of $E$ has full connected
monodromy. Indeed its image on $S^0$ has positive period dimension by
local Torelli and injective Kodaira--Spencer. A drop of generic
Mumford--Tate group on that image would place it in a proper special
subvariety of positive period dimension. On the smooth locus of $Z$,
connected monodromy is nontrivial, since otherwise a finite cover
would trivialize the local system and fixed part would force constant
periods. Normality in the generic derived group
\cite[Theorems~6.19 and 6.24]{Milne} and simplicity now give the assertion.
The same reasoning applies on $S^0$.

If a rank-two parameter outside $E$ had positive-dimensional
$k$-closure, apply Lemma~\ref{lem:periodcost} on the smooth locus of
that closure. This gives $2n\le d\le n$, impossible. Hence all
such parameters, and all their lifts, are algebraic. This step
requires no descent of $E$.

\paragraph{A scale for a sequence of distinct points.}
We adapt the use of varying scales in \cite[\S8]{EZP} to the
minimal size of a basis of Hodge endomorphisms.
Suppose there are infinitely many. Lift a sequence of distinct ones
to $S'$ and pass to a subsequence in one marked sector and frame
chart of \cite[\S6]{EZP}. Use the closed affine coordinates of
\cite[\S7.6]{EZP}, including inverses of local boundary equations.
All data of the family, level, charts and markings are fixed.
Work in an ordinary countably saturated ultrapower over the positive
integers, writing $x=[x_i]$ for the sequence. Algebraic and
differential statements about internal varieties below hold
componentwise on a set in the ultrafilter.

In the fixed Betti marking put
\[
 u=\max\{2,[\Q(x):\Q],\lceil h(x)\rceil\},
\]
where $h$ is absolute logarithmic affine height.
Northcott's theorem
makes $u$ infinite. Use the precision exponent $g=4$ of
Section~\ref{sec:inputs}. For a low polynomial $b$,
the degree of $b(x)$ over $\Q$ and its logarithmic height are each
at most $u^{1+o(1)}$ by the field bound and polynomial evaluation.
Thus if $b(x)\ne0$ the product formula gives
\[
 \big|\log|b(x)|\big|\le u^{2+o(1)} .
\]
In particular $x$ is moderate and has gap.

The comparison graph tuple $p=(x,c(x))$, with the Tate block and all
matrix inverses included, is moderate as well. In local boundary
coordinates the regularized comparison
\[
 c(z)\exp\left(-\sum_j\frac{\log z_j}{2\pi i}N_j\right)
\]
and its inverse are bounded on the narrowed sector by holomorphic
invertible extension. The exponential is a polynomial in the logarithms
because the $N_j$ are commuting nilpotents. The preceding estimate
bounds the real parts of these logarithms, while their imaginary
parts stay bounded in the chosen sectors. Algebraic frame changes
and inverses are moderate by the same estimate.

\paragraph{A small plane in the fixed marking.}
Write $P$ for the cup-orthogonal projector onto the rational extreme
plane at $x$, interpreted componentwise. We claim that the logarithmic
height of its matrix is $u^{o(1)}$. Let $H$ be the least bound for the
absolute numerators and positive denominators in a rational basis of
$\End_{\rm HS}(V_x)$, also taken componentwise. In fact $H\le u^C$
for some standard $C$. Otherwise at the new infinite scale $H$ the
point $x$ has subpower degree and logarithmic height. Its singleton
is low. Apply Hypothesis~\ref{hyp:scale}(i) there to $(V\otimes V)(3)$.
The fixed polarization identifies this tensor with $\End(V)$ and gives
a basis of size $H^{o(1)}$, contradicting minimality.

Choose such a minimizing basis $E_1,\ldots,E_m$. Write $\lambda_j$
for the eigenvalue of $E_j$ on $H^{3,0}$. Characteristic polynomials
in bounded dimension give bounded joint degree and logarithmic heights
$O(\log u)$ for the $\lambda_j$. The intersection
\[
                     D=\bigcap_j\ker(E_j-\lambda_j I)
\]
contains $H^{3,0}$ and lies in $\im P$ since $P$ is a rational linear
combination of the $E_j$ acting as the identity on that line. Hence
$D+\overline D=\im P$ after complexification. Fixed-size minors give a
basis matrix $A$ for this sum of logarithmic height $O(\log u)$.
For the cup matrix $J$ the formula
$P=A(A^{\mathsf t}JA)^{-1}A^{\mathsf t}J$ gives the same bound on the
rational projector. The inverse exists by nondegeneracy on the plane.

\paragraph{The moving locus.}
Return to scale $u$. The residue low locus $X_0$ of $x$ is irreducible
and contains $x$ by gap. It has positive dimension, since otherwise
both the degree and logarithmic height of $x$ would be subpower,
contradicting the definition of $u$.
Each relevant componentwise variety contains
$x_i$ outside the inverse image of $E$, so the preceding monodromy
argument applies to it. The generic Mumford--Tate group $M_{X_0}$ of
the marked system therefore projects onto a group containing
$\Sp_{2n+2}$ on $V$. By Hypothesis~\ref{hyp:scale}(ii), the residue low
locus $Y$ of $p$ admits a representative $q=(y,c(y))$ with gap on
the graph in the continued marking, satisfying
\[
 \Omega_q(T_qY)=\Lie(M_{X_0})_{\C},\qquad
 \Omega=\sigma^{-1}\nabla\sigma ,
\]
where $\sigma$ is the variable frame. This differential is evaluated
on the algebraic locus $Y$. Every low polynomial equation true at
$p$ is true at $q$ by gap and therefore on $Y$ by exact low
genericity.

In particular the equations
\[
                 (I-P)\sigma_V^{-1}\omega(z)=0
\]
are low after clearing fixed denominators, and hold on $Y$. The
denominators nonzero at $x$ have moderate inverses by the product
formula, hence remain units at $q$. Set $v_0=\sigma_V(q)^{-1}\omega(y)$.
For $\xi\in T_qY$ vertical
over the base, differentiation gives
$\Omega_{V,q}(\xi)v_0\in\im P$ because the connection term vanishes
vertically. The map
\[
 T_qY\longrightarrow V_{\C}/\im P,\qquad
 \xi\longmapsto\Omega_{V,q}(\xi)v_0\bmod\im P
\]
has rank at most $d$. By submersion and the full symplectic action
on $v_0\ne0$ it has rank $2n>d$. This contradiction proves finiteness.
\end{proof}

\paragraph{A smaller input for finiteness.}
The proof works with just $h(P)=u^{o(1)}$ along the algebraic
rank-two sequences in question. A subpower bound for the
\emph{logarithmic} heights of an endomorphism basis at this same
scale also suffices by the intersection argument. The change of
scale above uses the stronger \emph{absolute} size bound at low points.
In the positive-dimensional case one only needs a gap representative
$q=(y,\sigma)$ of the same residue with projected discrepancy image
containing $\mathfrak{sp}(V_\C)$. Indeed the proof uses only the
equations on $Y$, invertibility of the frame and the vertical
differential. The frame need not be the comparison at $y$.
In fact, if the discrepancy image lies in $\Lie(M_{X_0})_\C$,
it has codimension at least $2n-d$ there. Evaluation on $v_0$
modulo $\im P$ has rank $2n$ on the ambient Lie algebra and at most
$d$ on the image. We retain the graph requirement for the isolated-point argument below.

\subsection{Density and the double octic}

Compare the fixed-charge definition and density result in the
Dolgachev setting in \cite[Definition~2.0.1 and Proposition~3.5.1]{LamTripathy}.
The local argument below also gives isolation for a fixed marked charge.

\begin{lemma}\label{lem:density}
On a marked deformation chart of dimension $n=h^{2,1}>0$ with
invertible Kodaira--Spencer map, the union of the two attractor ranks
is countable and analytically dense.
\end{lemma}
\begin{proof}
Choose a nonvanishing holomorphic generator $v(s)$ of $F^3$.
In flat coordinates the real map
\[
 (s,a)\longmapsto av(s)+\overline{av(s)}\in V_{\R},
 \qquad a\in\C^\times
\]
is a local diffeomorphism. Varying $a$ fills the extreme real plane.
Modulo this plane the base derivative fills the real part of the
middle types by contraction with $av(s)$ and local Torelli. Dimensions
agree. Every open patch therefore meets the inverse image of a
nonzero rational vector. Each such inverse image is discrete in a
second-countable space, hence countable. Project to the base and
take the countable union. For a fixed charge the coefficient $a$ is unique
where it exists and varies continuously on the solution set, by
projection to the extreme types. Thus isolation survives projection.
\end{proof}

In a family as in Theorem~\ref{thm:finite} with generically invertible
Kodaira--Spencer map, rank one is consequently analytically dense.
Indeed one can avoid the proper closed exceptional set and the finite
remaining rank-two locus in any open patch. By the forward implication
of Theorem~\ref{thm:arithmetic}, under Hypothesis~\ref{hyp:point}
none of these rank-one fibers has a number-field model.

\begin{corollary}\label{cor:double}
Under Hypotheses~\ref{hyp:point}, \ref{hyp:relative} over $k$
and~\ref{hyp:scale}, rank-one fibers without number-field models
are analytically dense in the family of resolved double covers of
$\mathbf P^3$ branched over eight planes in general position. This
answers \cite[Question~1.1.5]{LamTripathy} negatively under these
hypotheses.
\end{corollary}
\begin{proof}
Normalize the ordered planes by fixing a projective frame in the
dual space. The remaining three planes give a nine-dimensional open
of affine space over $k$. Blow up the strict transforms of the pairwise
lines in a fixed order and normalize the pulled-back double cover.
Equivalently, take the double cover of the blown-up base branched
along the disjoint strict transforms of the planes. Each center has
branch multiplicity two, so the exceptional square factor is removed
by normalization. These operations are defined over $k$.
By \cite[\S2.1, Lemma~2.1 and Corollary~2.2]{GSSZ}, $h^{2,1}=9$ and
the classifying map is dominant and generically finite onto the
configuration moduli. The infinitesimal deformation calculation gives
generically invertible Kodaira--Spencer map. This is a good family
in the sense of that reference, so by its Theorem~6.5 the monodromy
is Zariski dense in
$\Sp_{20}$. The two competing ranks in the preceding proof are
therefore at most $9$ and exactly $18$. Even an unpolarized model
over $k$ would carry the given polarization over $k$, by the Picard
scheme argument of Lemma~\ref{lem:hilbert}.
\end{proof}
% ---- direct ----
\subsection{A direct route from finite-precision comparison}
\label{sec:direct}

There is a way to obtain both the point and the dimension arguments
without invoking the general theory of relative periods. The key is that
the displacement allowed by the lifting assertion vanishes at an isolated
solution. This observation also reduces the inputs needed for finiteness.

\begin{proposition}[Comparison at an isolated solution]\label{prop:isolated}
Suppose that Hypothesis~\ref{hyp:scale}(ii) is available for a fixed
presented system over a smooth integral $k$-base $S$. Let $x$ be $k$-generic
and $p=(x,c(x))$ a standard graph point, with no auxiliary variables.
Suppose $p$ is isolated on the local comparison graph by finitely many
algebraic equations over $k$ in the base and frame coordinates.
For the $k$-Zariski locus $W$ of $p$, in a local marking one has
\[
                  \Omega_p(T_pW)=\Lie(M_S)_\C.
\]
\end{proposition}

\begin{proof}
Choose an interior chart at $x$ and work with the constant sequence $p$
at any infinite scale, with $g=4$. Use the full affine tuple,
including the separate Tate block and all inverse coordinates. It is
moderate. Part~(ii) supplies a
graph point $q$ with gap differing negligibly from $p$. The isolating
equations are low and vanish at $p$. They take negligible values at
$q$, so by gap they vanish there. Every sufficiently close graph point
in the fixed marking satisfying them equals $p$. Applying this fact
componentwise in one fixed standard neighborhood gives $q=p$ in the
ultrapower. Only the fixed isolating equations and ordinary local
uniqueness are used in this step. Gap now holds for $p$, hence
also for its coordinate projection $x$.

For a constant tuple with gap its residue low locus is the scalar
extension of its ordinary $k$-Zariski locus. Indeed the latter has fixed
low equations. Conversely every internal low list of equations holding at the
constant tuple is represented, on a set in the ultrafilter, by ordinary
finite lists over $k$ holding at that tuple. Each list vanishes on
the ordinary locus. This gives the constant internal varieties
associated to $W$ and $S$, respectively. The submersion of part~(ii) is now an equality of scalar
extensions of fixed complex linear spaces, hence the stated equality.
\end{proof}

\begin{corollary}\label{cor:reduced}
For the systems below, part~(ii) of Hypothesis~\ref{hyp:scale} suffices
for both implications of Theorem~\ref{thm:arithmetic}. Parts~(i) and~(ii)
together suffice for Theorem~\ref{thm:finite} and
Corollary~\ref{cor:double}. Here the hypothesis must cover the indicated
point systems, the minimal spreads and the restrictions to smooth
$k$-closures as well as the original families.
\end{corollary}

\begin{proof}
Use the same affine presentation, level cover and Tate block as in
Theorem~\ref{thm:finite}, shrinking about the generic point. For the
conjugate pair over a point the local graph is a singleton. The proposition
gives the full Lie image on the joint comparison, since the base term
of $\Omega$ vanishes. Project away the extra Tate block. A tangent vector
at $p$ of its $k$-locus defines a $k$-derivation of $k(p)$ into $\C$ by
differentiating the coordinate functions. It extends to $\C$ by a
transcendence basis and separability. This gives Hypothesis~\ref{hyp:point}.

Next take a rank-two $k$-generic point with injective Kodaira--Spencer
map, and write $P$ for the fixed rational projector in the local marking.
The frame condition
\[
                 (1-P)\sigma_V^{-1}\omega(z)=0
\]
isolates $p$ on the graph. In fact the differential on the graph
at $x$ is injective by contraction with the volume form followed by
projection modulo $L_{X_x}$, exactly as in local Torelli. The equation
is algebraic over $k$ and holds on $W$. On tangents to $W$ vertical over
the base we therefore have $\Omega_V(\xi)v\in L_{X_x}$. The proposition
and inclusion of connected monodromy in the generic Mumford--Tate group
give
\[
 \dim(\mathfrak n v\bmod L_{X_x})\le
 \dim\big(T_pW/\ker(d\operatorname{pr}_S|_{T_pW})\big)\le\dim S .
\]
The left side is the sum in Lemma~\ref{lem:periodcost}.
This recovers that lemma in every use above, namely the minimal spread and
the smooth $k$-closures inside the open with injective Kodaira--Spencer.
The remainder of the proofs is unchanged.
\end{proof}

The distinction between a constant graph point here and a varying
sequence in Theorem~\ref{thm:finite} is essential. In the latter case
there need be no uniform neighborhood of isolation. To treat the period tower by this method we will need a separate
isolation argument with auxiliary systems in \S\ref{sec:tower}.
% ---- moduli ----
\section{From a model to one embedding}\label{sec:moduli}

The order of the quantifiers in \cite[(8.9)]{Moore} matters. Even a
translation of the affine line can take infinitely many transcendental
parameters to algebraic values. We first pass from the intrinsic positive
assertion to an embedding. The negative assertion will require joint
independence.

\begin{corollary}[The weak embedding assertion]\label{cor:weak}
Assume the rank-two descent direction of Theorem~\ref{thm:arithmetic}.
Fix the polarized deformation problem and the Hilbert polynomial.
There is a single locally closed algebraic embedding of its coarse moduli
space into projective space in which every rank-two point is algebraic.
\end{corollary}

\begin{proof}
Use the coarse moduli scheme of polarized manifolds with semiample canonical
sheaf over $k$ from \cite[Theorem 1.13]{Viehweg}. The two-variable polynomial
there is $\chi(H^{a}\otimes K_X^{b})=\chi(H^a)$ for the polarization $H$.
The Calabi--Yau conditions can be imposed on the corresponding moduli locus
as in the discussion following that theorem. Take a quasi-projective
embedding over $k$ once and extend scalars to $\C$. Equivalently one may
use the double Hilbert presentation with consecutive sufficiently
high powers $H^\nu,H^{\nu+1}$ and its geometric quotient
\cite[Theorem~1.52, Proposition~7.7 and \S7.5, Theorem~7.20]{Viehweg}. Their tensor quotient recovers
$H$ including any torsion information. Formation of the geometric
quotient commutes with extension of algebraically closed fields in
characteristic zero. On invariant affine opens, flat base change preserves the
equalizer defining the invariant ring, and geometric fibers remain
orbits. The connected components are unchanged under this extension.
By the assumed implication each polarized pair of rank two comes from
a $k$-point. Its projective coordinates belong to a number field since
only finitely many are needed. The field may depend on the point.
\end{proof}

\subsection{An alternative descent hypothesis}

There is a short, separate reduction of the positive implication which
clarifies how it relates to Hodge loci. Assume instead the isolated-point
case of \cite[Theorem 3.1]{ZY}, conditional there on (A1)--(A2).
Use the family from Lemma~\ref{lem:hilbert} at the $k$-generic point $x$.
Let $P$ be the rational cup-orthogonal projector onto the extreme
plane and transport it flatly on a small simply connected chart.
Its Hodge locus is a local Hodge locus in $\End(V)$, equivalently in its
dual by the trace pairing. The section is integral after multiplication by
a fixed integer.

At any nearby point of this locus the restriction to the holomorphic
line has eigenvalue $0$ or $1$. Only $1$ occurs sufficiently close to $x$,
since the line at $x$ lies in the image and the kernel is closed. Thus the
line stays inside the fixed plane $\im P$. The differential at $x$ of the
condition $F^3\subset\im P$ is injective by local Torelli and the
injective Kodaira--Spencer map, since its image before reduction lies
in $H^{2,1}$ modulo $F^3$. The condition isolates $x$ analytically.
The cited descent assertion gives $x\in S(k)$, proving the claim.
In the isolated case of the proof of \cite[Theorem~3.1]{ZY}
one adjoins a unit coordinate to the Hodge row. This rules out a
nontrivial scalar orbit of dimension one. The argument uses their
(A1)--(A2), which again draw on \cite[\S\S4--7]{Orbit}.
It supplies neither the rank-one exclusion nor finiteness.
% ---- mellin ----
\section{A common rational normalization at large complex structure}
\label{sec:mellin}

A logarithmic solution can be changed by an arbitrary complex multiple
of the regular solution. This changes their ratio by a constant and
can change its algebraicity. We fix the constant from a real period.
The same computation produces the rational double-logarithm cycle
needed for a sequence of charges.
For the relation between periods and the Gamma class on complete
intersections see Iritani \cite[Theorems~1.1 and 5.7]{Iritani}.
Abouzaid, Ganatra, Iritani and Sheridan study the positive real locus
for Batyrev mirrors \cite[\S1.3, Theorem~B]{AGIS}. We need the exact
constant in the logarithmic period in each of two coordinates.

Let $\boldsymbol d=(d_1,\ldots,d_b)$ have $d_i\ge2$ and
$\sum_i(d_i-1)=4$. Write
\[
 D=\prod_i d_i,\qquad B=\prod_i d_i^{d_i},\qquad
 G(u)=\prod_i\frac{(1+\sum_{j=1}^{d_i-1} u_{ij})^{d_i}}
                          {\prod_{j=1}^{d_i-1} u_{ij}} .
\]
In the positive orthant take logarithmic coordinates $v_{ij}=\log u_{ij}$,
$H(v)=\log G(e^v)$ and $V(L)=\operatorname{vol}\{v:H(v)\le L\}$,
with Lebesgue measure in $v$. Put $x=e^{-L}$.
For $0<x<B^{-1}$ let $y_j$ be the coefficient of $h^j$ in
\begin{equation}\label{eq:fr}
 x^h\sum_{n\ge0} x^n\prod_i
       \frac{\prod_{m=1}^{d_i n}(d_i h+m)}
            {\prod_{m=1}^{n}(h+m)^{d_i}} .
\end{equation}
We choose the real logarithm here and use analytic continuation for
other arguments. Set
\[
  C_2=\tfrac12\zeta(2)\sum_i(d_i-d_i^2),\qquad
  C_3=\tfrac13\zeta(3)\sum_i(d_i^3-d_i).
\]

\begin{lemma}[Positive real cycle]\label{lem:mellin}
Put $\theta=x\,d/dx$. The functions $y_0,\ldots,y_3$ form a solution
basis of
\[
 \left[\theta^4-xD\prod_i\prod_{j=1}^{d_i-1}(d_i\theta+j)\right]y=0.
\]
The density of the logarithmic volume satisfies
\begin{equation}\label{eq:mellin}
              V'(-\log x)=D(-y_3-C_2y_1+C_3y_0).
\end{equation}
Suppose on a positive interval this density equals the period of a
single-valued \emph{holomorphic section} of the relative volume line,
evaluated on a locally flat rational cycle $\gamma$ in a symplectic
local system of rank four. The section is defined on the punctured
disk or on a cover of winding $e>0$. Write $T$ for monodromy on cycles along
its positive generator. Then $T$ is unipotent. For
$N=(\log T)/e$ the following cycles give a rational basis.
\[
 b_0=N^3\gamma,\quad b_1=N^2\gamma,\quad
 b_2=N\gamma-\frac{C_2}{(2\pi i)^2}b_0,\quad b_3=\gamma .
\]
Their periods in order are
\begin{equation}\label{eq:mellin-periods}
 -D\big((2\pi i)^3y_0,\ (2\pi i)^2y_1,\ (2\pi i)y_2,\
              y_3+C_2y_1-C_3y_0\big).
\end{equation}
The first two cycles span an isotropic plane.
\end{lemma}

\begin{proof}
Each block of $H$ has positive definite Hessian, the covariance of
a distribution of full support on the origin and the standard basis
vectors, multiplied by $d_i$. The block function is bounded below by
$d_i\max(0,v_{i1},\ldots,v_{i,d_i-1})-\sum_j v_{ij}$.
This bound is positive on the unit sphere in the block. Thus $H$ is
proper and strictly convex, with minimum $\log B$ at $v=0$.
Coarea gives the density on every level $L>\log B$. It is the integral
of the residue of $\bigwedge dv_{ij}/(1-xG)$ over the level, up to
orientation, since $d(1-xG)=-dH$ there.

Extend the density by zero to $L<\log B$. Its Laplace transform for
$\Re s>0$ is
\begin{equation}\label{eq:dirichlet}
 M(s)=\int_{\log B}^\infty e^{-sL} V'(L)\,dL
     =\int_{\R^4} e^{-sH(v)}\,dv
     =\prod_i\frac{\Gamma(s)^{d_i}}{\Gamma(d_i s)} .
\end{equation}
Indeed, substitute $u_{ij}=e^{v_{ij}}$ and apply the Dirichlet
integral to each block, with $d_i$ equal exponents $s$.
The recurrence of the Gamma function gives
\[
 s^4 M(s)=D\prod_i\prod_{j=1}^{d_i-1}(d_i s+j)M(s+1).
\]
Under the transform $\theta=-d/dL$ acts by $-s$ on distributions
and multiplication by $x$ shifts $s$ to $s+1$. The factors
$j-d_i(s+1)$ give the same product after reversing $j$ and using
the even number of factors. This proves the differential equation
for the density. For injectivity, damp by $e^{-aL}$ with $a>0$ and
use Fourier uniqueness for tempered distributions. The damped density
is integrable and its finitely many distributional derivatives are
tempered. In particular no endpoint terms have been dropped.

The ratio of consecutive series coefficients in \eqref{eq:fr} gives
the displayed operator with residual $h^4x^h$. The series converges
locally normally for $|x|<B^{-1}$ away from the log cut and $h$ near
zero. The first four coefficients solve the homogeneous equation and
are independent by their leading polynomials $(\log x)^j/j!$.
At $s=0$ the Taylor expansion of $\log\Gamma(1+s)$ gives
\[
 M(s)=\frac{D}{s^4}\big(1+C_2s^2+C_3s^3+O(s^4)\big).
\]
A solution at $x=e^{-L}$ differs from a polynomial in $L$ of degree
at most three by $O(e^{-L}(1+L^3))$ as $L\to\infty$.
The principal part of its transform therefore recovers the entire
polynomial. Here it is $D(L^3/6+C_2 L+C_3)$, which proves
\eqref{eq:mellin}.

The identity theorem gives equality of the period germs on the
chosen branch. Continuation adds $2\pi i e$ to $\log x$. Four consecutive
continuations of the cubic solution are linearly independent by
finite differences. Since the homology has rank four, the period map
from cycles to germs is an isomorphism after complexification.
On these germs $T$ is unipotent and $N$ sends $y_j$ to $2\pi i\,y_{j-1}$
for $j>0$, killing $y_0$. This yields \eqref{eq:mellin-periods}.
The correction $C_2/(2\pi i)^2=\sum_i(d_i^2-d_i)/48$ is rational.
Finally $N$ is skew-adjoint for the pairing since the unipotent
one-parameter group generated by $T$ preserves it. As $N^4=0$,
$\langle N^3\gamma,N^2\gamma\rangle=0$.
\end{proof}

The two uses of the lemma have $(D,B)=(5,3125)$ and $(9,729)$.
Their corrections to the double-logarithm cycle are $5/12$ and $1/4$,
respectively. When only the invariant and single-logarithm cycles are
needed, the absence of a quadratic term in the density already suffices.
% ---- joint ----
\section{Joint independence on the mirror quintic}\label{sec:joint}

Write $U=\mathbf P^1\setminus\{0,5^{-5},\infty\}$ and $z=(5\psi)^{-5}$.
We work on the $z$-line, so that distinct parameters do not include
different choices of a fifth root. We first prove a geometric statement
about arbitrary pullbacks of the variation. It will let us apply the
relative period bound to several attractors at once, even before we know
the dimension of their joint algebraic locus.

\subsection{An arithmetic model and its periods}

Use the toric compactification of
\[
   x_1+x_2+x_3+x_4+\frac{z}{x_1x_2x_3x_4}=1 .
\]
This is the simplex mirror of the quintic
\cite[Theorem 5.1.1 and Example 5.1.2]{Batyrev}. On the dense torus
of the Dwork quintic with coordinates $X_1,\ldots,X_5$, the five terms
on the left are $X_i^5/(5\psi\prod_j X_j)$.
Fix a maximal projective crepant subdivision of the ambient fan.
Each proper face polynomial has affinely independent support, and on
the full torus a singularity would force all five terms to be $1/5$.
The hypersurfaces are therefore nondegenerate on $U$. The Newton simplex
has only its five vertices and the origin as lattice points.
By \cite[Corollaries 4.2.3 and 4.5.1, \S5.1]{Batyrev} the resulting
threefolds are smooth Calabi--Yau varieties with $h^{2,1}=1$.
The equations are sections of the same line bundle in a fixed toric
variety, with every fiber an effective Cartier divisor. This gives a
flat, hence here smooth, projective family over $U$, polarized by a
fixed ample bundle. The fan and equation give this family over $\Q$.

Put $x_5=1-\sum_{i=1}^4 x_i$ on the positive open simplex and
$u_i=x_i/x_5$ for $1\le i\le4$. Its level $\prod_{i=1}^5 x_i=z$
is the real cycle of Lemma~\ref{lem:mellin} for
\[
 G=\frac{(1+\sum_{i=1}^4 u_i)^5}{u_1u_2u_3u_4},\qquad zG=1 .
\]
Indeed, dividing the wedge of four logarithmic differentials in $x$ by
$1-\sum_{i=1}^4 x_i-z/\prod_{i=1}^4 x_i$ gives their counterpart
in $u$ divided by $1-zG$. The Jacobian in logarithmic
coordinates is $x_5$, which cancels the same factor in the denominator.
By toric adjunction the boundary poles of the logarithmic
volume form cancel against the poles of the anticanonical Laurent
equation. The residue is an algebraic generator of the volume line.

For clarity, write $y_j$ for the normalized Frobenius solutions of
Lemma~\ref{lem:mellin}, with leading polynomials $(\log z)^j/j!$.
For $\theta=z\,d/dz$ the operator is
\[
  \theta^4-5z\prod_{\nu=1}^4(5\theta+\nu).
\]
The real period and its continuations span the solution space.
The monodromy has Zariski closure $\Sp_4$. At $0$ there is one
unipotent block of length four, at $5^{-5}$ a transvection,
and at $\infty$ finite monodromy of order five. See
\cite[\S\S2--3]{LaporteWalcher} in this coordinate and
\cite[\S1]{BravThomas} with the maximally unipotent point at infinity.

Here is a direct check. The logarithms at zero give the full block.
The exponents at infinity are $j/5$ for $1\le j\le4$. In the coordinate
$s=3125z-1$ the two highest derivative coefficients are $-s+O(s^2)$
and $-2+O(s)$. In the equation in degree $n\ge0$ the multiplier of
the Taylor coefficient of order $n+3$ is
$-(n+3)(n+2)^2(n+1)$. Thus the first three coefficients are free,
and the three formal solutions converge by regular singularity.
Conifold monodromy fixes a hyperplane and cannot be trivial by the
product relation and the spectra at the other two points. It is
therefore a symplectic transvection.

For a direct density check take local generators $M_0,M_c$ at zero
and the conifold with $M_0M_c$ inverse to the generator at infinity.
The latter has the four primitive fifth roots as eigenvalues. If $u$
spans $\im(M_c-1)$, then $M_0^i u$ span the space, since $M_0M_c$
would be unipotent on the quotient by their span. Thus the polynomial
$Q(u,M_0^m u)$ is nonzero. Choose $m>0$ integral so it does not vanish
at $m,2m,3m$. The vectors $u_i=M_0^{im}u$ for $0\le i\le3$ form a
basis since $M_0^m$ and $M_0$ generate the same polynomial algebra
by the finite logarithm. Their off-diagonal pairings are nonzero.
Under $\mathfrak{sp}(V)\simeq\operatorname{Sym}^2 V$ the Lie algebra
of the closure contains the conjugate transvection logarithms,
nonzero multiples of $u_i^2$. Their brackets give all $u_i u_j$
by the nonzero pairings, proving density.

We need the first nonconstant correction to the double logarithm.
Write
\begin{align*}
 f&=y_0, & y_1&=f\log z+g, &
 2y_2&=f\log^2 z+2g\log z+h,\\
 T&=y_1/f, & R_2&=2y_2/f=T^2+\delta(z), &
 \delta&=h/f-(g/f)^2 .
\end{align*}
Here $f(0)=1$, $g(0)=h(0)=0$, and
\begin{equation}\label{eq:quintic-delta}
   g'(0)=770,\qquad h'(0)=1150,\qquad \delta'(0)=1150.
\end{equation}
Indeed the first two derivatives at $\rho=0$ of
$5\prod_{\nu=1}^4(5\rho+\nu)/(1+\rho)^4$ give the first two numbers.

\subsection{The geometric input}

\begin{lemma}[Joint monodromy]\label{lem:jointmon}
Let $z_1,\ldots,z_s$ be pairwise distinct nonconstant maps from a
smooth irreducible complex algebraic variety to $U$. The connected
algebraic monodromy of the direct sum of the pulled-back third
cohomologies is $\Sp_4^s$.
\end{lemma}
\begin{proof}
It suffices to prove the assertion on a smooth curve. Choose a point
where the values are distinct and every differential is nonzero.
In an affine chart, cut out a smooth curve germ through this point
with tangent outside the finitely many kernels, and take the smooth
open of its algebraic component. Such a germ is obtained by choosing
regular functions with independent differentials annihilating the
specified tangent line. Each map on the curve induces a finite-index
image on fundamental groups, as is seen by restricting to a finite
covering away from finitely many values. Thus each projection of the
connected group is $\Sp_4$.

Its complex Lie algebra is semisimple since its solvable radical
projects to a solvable ideal in each factor. Exactly one simple
summand maps isomorphically onto each target factor, as different
summands commute. If the product is not full, two projections use
the same summand. The resulting pair of Lie algebras is related by
an automorphism of $\mathfrak{sp}_4(\C)$, necessarily inner since
the Dynkin diagram has no automorphism. The standard representations
are then isomorphic on the connected group.

Take a connected finite \'etale cover killing the component group.
For the two pullbacks, say the first and second, the space of flat
maps is a line by Schur's lemma. Invariants commute with scalar
extension, so this line is defined over $\Q$. The theorem of the
fixed part on the Hom variation \cite[Theorem 6.24]{Milne} makes it
a rational Hodge structure of weight zero and dimension one, hence
of type $(0,0)$. A nonzero flat map therefore identifies the two
holomorphic lines.

On the smooth complete model of this cover take a point above
$z_1=0$. The pulled-back local monodromy has a block of length
four. By the list of local monodromies the same point lies over
$z_2=0$. Let $e_i>0$ be the two orders of vanishing. On a sector
there the two columns of periods agree up to a scalar function and
an invertible constant change of cycles. This change respects the
kernels of successive powers of the logarithm of local monodromy,
since ramification multiplies that logarithm by $e_i$.
In the solution basis these kernels are precisely the spaces of
logarithmic degree at most $0,1,2,3$, respectively. Dividing by
the invariant periods thus gives constants satisfying
\[
 T(z_2)=aT(z_1)+b,\qquad
 R_2(z_2)=A R_2(z_1)+B_1 T(z_1)+C_1,\qquad a=e_2/e_1 .
\]
Since $T(z_1)$ is unbounded and both corrections $\delta(z_i)$
tend to zero, the quadratic, linear and constant terms give
$A=a^2$, $B_1=2ab$, $C_1=b^2$. Hence
$\delta(z_2)=a^2\delta(z_1)$. The simple zero in
\eqref{eq:quintic-delta} forces $e_1=e_2$, so $a=1$.
Local invertibility of $\delta$ now gives $z_1=z_2$ as germs and
then as maps, a contradiction.
\end{proof}

\subsection{Arbitrary rank-one parameters}

Wu and Peng \cite[\S\S1, 7]{WP} treat mirror-quintic periods at
algebraic parameters with full dyadic image. Their separation of
curve periods uses a simultaneous arithmetic group. Here the
parameters themselves vary and occur among the numbers whose
transcendence degree we compute. Under Hypothesis~\ref{hyp:point}
the rank-one parameters cannot be algebraic by
Theorem~\ref{thm:arithmetic}. Thus the two results concern disjoint
sets of fibers under our assumptions.

For $z\in U(\C)$ let $v_z$ denote the Betti column of the algebraic
volume form above in any rational marking, and let $[v_z]$ denote
its projective class. Use $F=\bigcup_{j\ge0}\mathcal P_j$.

\begin{theorem}\label{thm:joint}
Assume Hypotheses~\ref{hyp:point} and~\ref{hyp:relative}, the latter
only for finite stages of the tower. The set of rank-one parameters
in $U(\C)$ is algebraically independent over $F$. More precisely, for a
finite conjugation-stable set $I$ of $s$ distinct rank-one parameters,
\[
 \trdeg_F F\big((z,[v_z])_{z\in I}\big)=3s,\qquad
 \trdeg_F F\big((z,v_z)_{z\in I}\big)=4s.
\]
For a set of $s$ distinct rank-one parameters with $u$ nonreal members
whose conjugates are absent, the two degrees are $3s+u$ and $4s+u$.
A ratio of two rational periods of the volume form at a rank-one
parameter, with nonzero denominator, is either rational or
transcendental over $F$.
\end{theorem}

\begin{proof}
Topological conjugation identifies the rational Betti spaces at
conjugate points and interchanges Hodge types. Thus rank is preserved,
and any finite set may be enlarged to a conjugation-stable one.
Write $V_z$ for the rational Betti space and choose a nonzero rational
charge $\gamma_z$ at each point. We first bound the dimension of the
possible projective columns by explicit algebraic conditions over $\Q$.

For real $z$, conjugation $J$ is an anti-symplectic involution on
$V_z$, since it reverses orientation in complex dimension three.
Its two eigenspaces $V_z^\pm$ are isotropic of dimension two.
The rational line of charges is stable, say
$J\gamma_z=\epsilon\gamma_z$ with $\epsilon=\pm1$.
The two extreme Hodge lines are exchanged, so the $\epsilon$-projection
of $v_z$ belongs to $\C\gamma_z$. This puts $[v_z]$ in the rational
projective plane
\[
  \mathbf P\big(\Q\gamma_z\oplus V_z^{-\epsilon}\big).
\]
For a nonreal conjugate pair, use the rational identification
$j:V_{\bar z}\to V_z$. The points $[v_z]$ and $[jv_{\bar z}]$
are distinct and span a projective line through $[\gamma_z]$,
with neither point equal to $[\gamma_z]$. This incidence variety is
geometrically irreducible of dimension four. One chooses a line
through the fixed point in $\mathbf P^3$, then two points on it
subject to the open conditions. Both projections are dominant.
Taking the product over conjugation orbits gives a geometrically
irreducible variety $D_I$ of dimension $2s$ containing our projective
tuple. The corresponding nonzero affine columns require at most $s$
further coordinates.

Suppose each $z\in I$ lies outside $\mathcal P_j$. This holds for
$j=0$ by the forward implication of Theorem~\ref{thm:arithmetic},
since an algebraic parameter gives a number-field model. Set
$K=\mathcal P_j(I)$ and $E=\mathcal P_{j+1}$.
On a smooth open of the actual $\mathcal P_j$-Zariski closure of
the tuple in $U^s$, every projection is nonconstant and the maps
are pairwise distinct. These properties persist over $\C$ since
$\mathcal P_j$ is algebraically closed. By Lemma~\ref{lem:jointmon}
the joint monodromy has dimension $10s$.

Take a block diagonal de Rham-to-Betti comparison matrix $P$ for
the direct sum, starting each de Rham basis over $K$ with the chosen
volume form. Hypothesis~\ref{hyp:relative} gives the lower bound below.
For the upper bound, each block has prescribed polarization multiplier
over $EK$, since the Tate period lies in $E$. After fixing a nonzero
first column the remaining freedom has dimension six, the dimension
of a stabilizer for the transitive action of $\Sp_4$ on nonzero
vectors. Hence
\begin{align*}
 10s &\le \trdeg_E EK(P)\\
     &\le 6s+\trdeg_E E\big((z,v_z)_{z\in I}\big)\\
     &\le 7s+\trdeg_E E\big((z,[v_z])_{z\in I}\big)\\
     &\le 7s+2s+\trdeg_E E(I)\le 10s .
\end{align*}
Equality gives joint independence of the parameters over $E$ and
genericity of the projective tuple on $D_I$ over $E(I)$. In
particular every parameter is outside $\mathcal P_{j+1}$, so the
argument iterates. All dimensions persist over $F$, since each
polynomial relation uses coefficients from a finite stage.

For an arbitrary finite set first adjoin the missing conjugates and
then project. Equality in the count means that the parameters are
independent, the projective tuple is generic on the product of the
incidences over the parameter field, and the scales of the affine
columns are independent over both. Retaining just one member of a
nonreal pair replaces a four-dimensional incidence by a dominant
projection to $\mathbf P^3$. Each such singleton therefore contributes
one parameter, three projective dimensions and one scale. This proves
the formulas with $u$ omitted conjugates.

For a nonreal parameter the projective column is generic in
$\mathbf P^3$, and for a real one it is generic in the specified
rational plane. A ratio of rational linear forms restricts to
a rational constant or a nonconstant rational function on that
space. Evaluation at the generic point proves the last assertion.
In particular, for a nonreal rank-one $z$, the independence of
$z,\bar z$ implies the independence of $\Re z,\Im z$ over $F$
by an invertible linear change of coordinates.
\end{proof}

\subsection{An explicit sequence in the convergence disk}

Candelas, Kuusela and McGovern develop expansions for attractors
near large complex structure, including the alignment equations on
the imaginary axis \cite[\S\S5.2 and 6.1]{CKM}. Here we work directly
with a ratio of rational periods on the real mirror quintic. We need
existence and uniqueness on one fixed interval for every positive integer.

Use the cycles $b_0,b_1,b_2,b_3$ of Lemma~\ref{lem:mellin} for
the quintic on $0<z<5^{-5}$. Their normalized column is
\[
 (1,\tau,R,W)^t,\qquad
 \tau=\frac{y_1}{2\pi i f},\qquad R=\frac{y_2}{(2\pi i)^2 f},
 \qquad W=\frac{y_3-10\zeta(2)y_1-40\zeta(3)y_0}{(2\pi i)^3 f}.
\]
Here $\tau,W$ are purely imaginary and $R$ is real.

\begin{proposition}\label{prop:real-sequence}
For each integer $m\ge1$ there is exactly one $z_m\in(0,1/6250)$
with $R(z_m)=-m$. These points are attractors and tend to zero.
\end{proposition}

\begin{proof}
Put $L=-\log z$, $a=g/f$ and $b=h/f$. Then
$-8\pi^2 R=L^2-2La+b$. For the coefficient $c_n=(5n)!/(n!)^5$
of $f$, those of $g$ and $h$ for $n\ge1$ are respectively
\[
 c_n d_n,\qquad c_n(d_n^2-25 H^{(2)}_{5n}+5H^{(2)}_n),
 \qquad d_n=5(H_{5n}-H_n),
\]
where $H_n^{(p)}=\sum_{j=1}^n j^{-p}$ and $H_n=H_n^{(1)}$.
The ratios $c_n/3125^n$ decrease and are below $1/25$ for $n\ge1$.
Also $0<d_n<5\log 5<9$, and the second multiplier lies between
$-50$ and $9d_n$. Thus $b\le9a$. On $0<3125z\le1/2$ summing the
geometric series and its logarithmic derivative gives
\[
 f\ge1,\quad 0\le a\le 9/25,\quad
 0\le\theta f\le 2/25,\quad
 \theta a\ge-18/625,\quad
 |\theta b|\le 162/25+(81/25)(2/25)<7 .
\]
It follows that $\theta(L^2-2La+b)=-2L+2a-2L\theta a+\theta b<0$
since $L>8$. The expression tends to infinity as $z\to0^+$,
and at $z=1/6250$ it is at most $L^2<(35/4)^2<8\pi^2$.
For the logarithm bound one can truncate the series for
$\exp(35/4)$ after degree $16$. This proves existence, uniqueness
and convergence to zero. The real part of the normalized column
at $z_m$ is $(1,0,-m,0)^t$, a nonzero rational charge in the dual
basis, integral after clearing denominators.
\end{proof}

\begin{theorem}\label{thm:triples}
Assume Hypotheses~\ref{hyp:point}, \ref{hyp:relative}
and~\ref{hyp:scale}. For all sufficiently large $m$, the point $z_m$
has rank one. For any $s$ distinct indices in this tail,
\[
 \trdeg_F F\big((z_m,f(z_m),\tau(z_m),W(z_m))_m\big)=4s .
\]
In particular deleting the fundamental periods $f(z_m)$ gives
transcendence degree $3s$.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:finite} excludes rank two on a tail. In the marking
above the first period is $-5(2\pi i)^3 f$, up to orientation, and
the normalized third entry is rational at $z_m$. Thus the displayed
field is precisely the field of the parameters and their affine
volume columns. Apply Theorem~\ref{thm:joint}. The argument gives
no effective cutoff for the rank.
\end{proof}

The invariant and single-logarithm cycles span $\ker N^2$.
Its saturation in integral homology modulo torsion is a primitive
Lagrangian by Lemma~\ref{lem:mellin} and so admits completion to a
symplectic basis.
Passing to an integral basis adapted to the monodromy flag changes
$\tau$ by a rational affine map of nonzero slope. Moreover
$2\pi i\,\theta\tau=1+\theta a>0$ on the indicated interval.
This gives a conditional failure of strong 8.2.1 in the original
convergence disk of \cite[\S8.2, Remark 2]{Moore}.

\paragraph{Dependence on the cycles.}
For the real sequence the flag matters. The plane spanned by $b_0,b_2$
is also isotropic, since $N^4=0$ and $N$ is skew-adjoint. Their ratio
$R(z_m)=-m$ is rational, with nonzero derivative by the strict
differential inequality in Proposition~\ref{prop:real-sequence}.
An integral basis of its saturation gives a rational fractional
linear change wherever the denominator is nonzero.

There is a stronger obstruction off the real axis. Take a nonreal
open patch of the punctured convergence disk where Kodaira--Spencer
is nonzero. By Lemma~\ref{lem:density} and Theorem~\ref{thm:finite}
rank-one points are dense there. At each such point
Theorem~\ref{thm:joint} makes the projective column generic in
$\mathbf P^3$ over $F$. Every nonzero rational row then gives a nonzero
period, and \emph{every} independent rational pair gives a ratio
transcendental over $F$, even if the pair is chosen separately at
each point.

\begin{corollary}[A single embedding for all charges]\label{cor:embedding}
Under the assumptions of Theorem~\ref{thm:joint}, any fixed
nonconstant algebraic map $U_{\C}\to\mathbf P^d_{\C}$ sends at
most finitely many rank-one parameters to algebraic points.
Under the additional scale hypothesis, this rules out the
charge-independent algebraic embedding in strong 8.2.2, even
with arbitrary complex coefficients.
\end{corollary}

\begin{proof}
Choose a nonconstant ratio of homogeneous coordinates of the map.
As a rational function of $z$ it belongs to $L(z)$ for some
finitely generated field $L/k$ of coefficients. Away from finitely
many exceptions, an algebraic image point forces $z$ to be algebraic
over $L$. By Theorem~\ref{thm:joint} there can be at most
$\trdeg_k L$ such rank-one parameters. The composite of the polarized
classifying map with any algebraic embedding is nonconstant, since
the periods vary. Theorem~\ref{thm:triples} supplies infinitely many
rank-one parameters. This is the quantifier in \cite[(8.9)]{Moore}.
\end{proof}
% ---- tower ----
\subsection{A second proof for isolated rank-one tuples}
\label{sec:tower}

The period-tower estimate in Theorem~\ref{thm:joint} also admits a
direct reduction to the lifting assertion. The advantage is that one
needs submersion only at isolated solutions. The price is that the
presentation must allow additional families realizing any finite list
of coefficients under consideration.

\begin{proposition}\label{prop:tower}
Theorem~\ref{thm:joint} still holds if its two comparison hypotheses
are replaced by Hypothesis~\ref{hyp:scale}(ii) for the point systems
of Corollary~\ref{cor:reduced} and the finite joint presentations
described below. For ordinary mixed periods we use the affine generator
description of \cite[Lemma 4.1 and the following spreading argument]{LL}.
\end{proposition}

\begin{proof}
Use the notation of the first proof, including the conjugation-stable
tuple $I$. Corollary~\ref{cor:reduced} rules out algebraic parameters.
The Kodaira--Spencer map of the quintic family is nonzero at every
parameter in $I$, since its zero set is proper algebraic over $k$.

\paragraph{Isolation of the charge conditions.}
For a real parameter, let $\pi_\epsilon=(1+\epsilon J)/2$.
The equation $\pi_\epsilon v_z\in\C\gamma_z$ isolates the parameter
on the local complex comparison graph. Indeed modulo the volume line
the derivative of the volume column is a nonzero $H^{2,1}$ direction.
Its projection under $\pi_\epsilon$ has a nonzero middle component
since $J$ takes $H^{2,1}$ to $H^{1,2}$. The multiple of the original
column disappears modulo the charge line after projection.
Here $J$ is a fixed rational matrix, even when the nearby parameter
is allowed to be complex.

For a nonreal pair, vary the two coordinates independently. Put
$v=v_z$ and $w=jv_{\bar z}$. Linearizing the incidence condition at
$\gamma_z=av+bw$ gives
\[
              a\,\dot v+b\,\dot w=0\pmod{\C v+\C w}.
\]
This follows by locally solving for $a,b$ using a nonzero two-row
minor. Both coefficients are nonzero and the two middle terms lie
in different Hodge types. Each parameter derivative must vanish.
Thus the incidence condition isolates the pair. All the conditions
used here are algebraic over $k$ in base and frame coordinates,
after clearing denominators.

\paragraph{A finite presentation of the coefficients.}
Assume each $z$ lies outside $\mathcal P_j$ and fix any finite list
$A\subset\mathcal P_{j+1}$. Each element of $A$ is algebraic over the field
generated over $\mathcal P_j$ by the entries of finitely many
period matrices over $\mathcal P_j$. Those matrices may be taken for smooth affine
top cohomologies with Tate twists by the generator description.
Use actual Betti and algebraic de Rham bases for the generators.
Collect in a tuple $t_j$ all necessary coefficients in $\mathcal P_j$,
including the parameters of these varieties, the algebraic basis data
and the coefficients in the algebraic relations for $A$.
Iterate down to $t_0$ in $k$.

More explicitly, write $c_r$ for the comparisons at $t_r$.
For $r\ge1$ each coordinate of $t_r$ satisfies a polynomial over the
field generated by earlier $t_i,c_i$, with nonvanishing derivative in
that coordinate. Use a separable minimal polynomial and clear the
nonzero denominators. The same is true of $A$ after the last step.
One can use inverse as well as direct comparisons. Spread each system
over a smooth open of the $k$-locus of its parameter tuple, shrinking
for a relative normal crossings compactification and algebraic frames.
Take the frames and connection matrices from the individual
parameter loci, and pull them back to the joint base. Any required
change from a chart frame on the interior is algebraic over $k$,
invertible near the point. In fact for $\widetilde\sigma=B\sigma$
the connection matrix becomes
$B\mathcal A B^{-1}-(dB)B^{-1}$, so $\Omega$ is unchanged.
Thus the data of stage $r$ depend only on $t_r$. The entries of
$A$ are algebraic outputs and are not free coordinates on this graph.

Take the smooth open of the actual $k$-locus of
$(t_0,\ldots,t_j,I)$ and pull back all these systems and the quintic
blocks. Include the Tate line and take a connected finite level cover
as required. Use the chosen lift of the tuple, which remains
$k$-generic. The triangular equations isolate all $t_r$ successively
on the comparison graph, starting with $t_0$ fixed. Together with
the charge equations they isolate the entire graph point, since the
cover is locally an isomorphism. Proposition~\ref{prop:isolated} applies.

\paragraph{Monodromy with the coefficients fixed.}
Inside the complex base with all $t_r$ fixed take the smooth open of
the $\mathcal P_j$-locus of $I$, extended to $\C$. It maps into the
chosen base after restriction to the open in use, because every
$k$-equation of the full tuple specializes to an equation over
$\mathcal P_j$ of $I$. This open contains the given tuple.
Replace it by the connected component of the pullback of the finite
\'etale level cover containing the chosen lift. This component surjects
onto the open, since its image is nonempty, open and closed.
The maps to the quintic curve remain pairwise distinct and nonconstant.
Lemma~\ref{lem:jointmon} gives the full product $\Sp_4^s$ on the
quintic blocks, acting trivially on every auxiliary block.
Functoriality of fundamental groups places this product with trivial
auxiliary action inside the connected monodromy of the ambient base.
The geometric variations, including the mixed affine generators, are
admissible with polarizable weight gradeds and integral lattices
modulo torsion \cite[\S2, Realizations]{LL}. By Andr\'e's theorem \cite[\S5, Theorem~1]{Andre},
ambient connected monodromy lies in the derived group of the ambient
generic Mumford--Tate group. This argument needs no Hodge genericity
of the fixed-parameter slice.

Let $W$ be the $k$-locus of the graph point. The submersion gives
$10s$ tangent vectors in $T_pW$ with these independent discrepancies
on the quintic blocks and zero discrepancies elsewhere. As in
Corollary~\ref{cor:reduced}, extend the corresponding derivations to
$\C$. They annihilate $t_0$, so zero discrepancy gives $D(c_0)=0$.
Differentiating the simple-root equations then gives $D(t_1)=0$.
Continuing shows that every $t_r,c_r$, and finally every member
of $A$, is killed. The connection term at stage $r$ vanishes as
soon as $D(t_r)=0$.

In this proof take the algebraic frames of the quintic blocks
over $k(z)$ on the quintic curve itself, pulled back to the joint
base, so that $P$ has no auxiliary basis dependence.
The restrictions of these derivations to $k(A,I,P)$ are linearly
independent over $\C$, since the quintic discrepancies depend
linearly only on the derivatives of the parameters and their
comparisons. Consequently
\[
              \trdeg_{k(A)} k(A,I,P)\ge10s .
\]
If this failed over $\mathcal P_{j+1}$, it would already fail for
a finite list $A$ by choosing a transcendence basis among the tuple
and finitely many coefficients of algebraic dependencies for the
remaining entries. This recovers the required lower bound at each
step. The upper bounds and induction are those of the first proof.
\end{proof}

\begin{remark}\label{rem:tate}
For the negative answers to the two strong conjectures one can dispense
with the coefficient tower altogether. Run the last argument only over
$k$, keeping the Tate entry among the fixed comparisons. This gives the
$10s$ lower bound over $k(2\pi i)$, which already contains the
polarization multipliers. The dimension count then gives joint
independence over $k(2\pi i)$. Finiteness supplies the rank-one tail as
before. Thus the strong counterexamples need neither arbitrary mixed
generators nor a conclusion over all ordinary periods.
\end{remark}
% ---- bicubic ----
\section{A rank-two special coordinate inside the convergence disk}
\label{sec:bicubic}

The mirror bicubic gives a test of weak 8.2.1 in the region specified
in \cite[\S8.2, Remarks 2--3]{Moore}. The numerical parameter of
\cite[(1.3) and \S3.3]{BKSZ} is $-1/(2^3 3^6)$ in the coordinate below. We use
the geometric splitting and point counts of Chen and Scheidegger.
The key question is whether the rational cycles
for the invariant and single-logarithm periods still give independent
functionals on the extreme summand.

For $\lambda\ne0$, $\lambda^6\ne1$, let $B_\lambda\subset\mathbf P^5$
be the intersection
\[
 x_0^3+x_1^3+x_2^3=3\lambda x_3x_4x_5,\qquad
 x_3^3+x_4^3+x_5^3=3\lambda x_0x_1x_2.
\]
Use the diagonal group $G_{81}$ of \cite[Definition 4.1]{ChenScheidegger}
and its crepant $G_{81}$-Hilbert resolution of the quotient.
Put
\[
 w=(3\lambda)^{-6},\qquad
 \lambda_*=i\sqrt2,\qquad w_*=-1/5832 .
\]
Write $X$ for the resolution at $\lambda_*$, with the rational model of
\cite[Theorem 4.17]{ChenScheidegger}. Set $H_j=\sum_{m=1}^j 1/m$ and
\begin{align*}
 a_n&=\frac{(3n)!^2}{n!^6},&
 f(w)&=\sum_{n\ge0}a_nw^n,&
 g(w)&=\sum_{n\ge1}6a_n(H_{3n}-H_n)w^n,\\
 y_0&=f,& y_1&=f\log w+g,&
 t&=\frac{y_1}{2\pi i f}.
\end{align*}

\begin{theorem}[Mirror bicubic]\label{thm:bicubic}
Use the geometric identifications and Frobenius trace formula of
\cite[Proposition 5.8, Theorem 5.13, (46) and Lemma 6.5]{ChenScheidegger}.
Then $r(X)=2$. The coordinate $t$ is the ratio of a single-logarithm
period to an invariant period on rational cycles. At $w_*$ its derivative
is nonzero and its value is nonreal. Both regular series converge there.
Under Hypothesis~\ref{hyp:orbit}, the two numbers
$f(w_*)$ and $y_1(w_*)$ are algebraically independent over
$k(2\pi i)$. Consequently $t(w_*)$ is transcendental over this field,
as is the coordinate for every integral basis adapted to the invariant
and single-logarithm periods.
\end{theorem}

\subsection{The variation on the resolved quotient}

We record why periods computed on the complete intersection give the
rational variation on the resolution. For smoothness of $B_\lambda$,
a vanishing gradient would force one triple to vanish and at most
one entry of the other to be nonzero, contradicting the equations.
In a dependence with both coefficients nonzero a zero entry forces
its whole triple to vanish, by the other two derivative equations
in that triple. The same dependence then forces the remaining entries
to vanish. With every entry nonzero, multiplying the three derivative
relations in each triple and combining the two products gives
$\lambda^6=1$, also impossible.

The group $G_{81}$ preserves the residue form
\cite[Lemma~4.8]{ChenScheidegger}. Form the relative Hilbert
scheme of $G_{81}$-clusters. It is projective over the curve, since
the fixed locus in the relative Hilbert scheme of $81$ points is closed
and the regular representation condition is open and closed there.
Every fiber is an irreducible smooth threefold resolving the quotient
crepantly by \cite[Theorem 1.2]{BKR}.
In fact the relative scheme is smooth over the curve. A dominating
component has dimension four and meets every fiber by properness.
Its intersection with each fiber has dimension at least three and
hence contains that entire fiber. Thus the local dimension at a
closed point is at least four. Its tangent dimension is at most four
since the relative tangent space has dimension three. Equality gives
smoothness and surjectivity of the differential to the curve.

The holomorphic volume form extends without zeros by crepancy.
Nontrivial stabilizers occur in codimension at least two since their
tangent actions preserve volume and a finite-order action linearizes
locally. A holomorphic one- or two-form on the resolution pulls back
over the free locus and hence extends on the smooth complete
intersection. It vanishes there by weak Lefschetz, so it vanishes
on the resolution as well.

Write $q$ for the quotient and $\rho$ for the resolution.
The family of quotients is locally topologically trivial by
equivariant parallel transport on $B_\lambda$, using an averaged
metric. On rational cohomology the two pullbacks give
\[
 H^3(B_\lambda,\Q)^{G_{81}}
 \ \xleftarrow{\ q^*\ }\ H^3(B_\lambda/G_{81},\Q)
 \ \xrightarrow{\ \rho^*\ }\ H^3(\widetilde{B_\lambda/G_{81}},\Q).
\]
Both are isomorphisms at $\lambda_*$ by
\cite[Lemma 4.9 and Theorem 5.13]{ChenScheidegger}, so they are
isomorphisms of rank-four local systems throughout. They preserve
the Hodge filtrations by functoriality. The cup pairings differ by
the covering degree on the left and agree on the right, by the
projection formula. In particular the identification also respects
isotropic subspaces on rational homology.

\subsection{A cycle fixing the additive constant}

On the chart $x_2=1$ with all coordinates nonzero write
\[
 r=x_5,\quad a=x_0^3,\quad b=x_1^3,\quad
 c=(x_3/r)^3,\quad d=(x_4/r)^3,\quad
 G=\frac{(1+a+b)^3(1+c+d)^3}{abcd}.
\]
Let $A_1,A_2$ be the ratios of the left to right sides of the two cubic
equations in order. Then $(A_1A_2)^3=wG$. For $\lambda>1$ the positive
real level $wG=1$ lifts to a real cycle on $B_\lambda$ by taking
positive cube roots and solving $A_1=1$ for $r>0$. This gives $A_2=1$
as well.

Here we use algebraic residues, with the local convention of taking the
coefficient of the wedge of the logarithmic differentials of the defining
equations. Let $\eta$ be the complete-intersection residue of the five
affine coordinate differentials divided by the two equations in
difference form. In logarithmic coordinates the ambient fraction is,
up to orientation,
\[
 \frac{1}{81(3\lambda)^2}
 \frac{d\log a\wedge d\log b\wedge d\log c\wedge d\log d\wedge d\log r}
 {(A_1-1)(A_2-1)}.
\]
Indeed the two monomials in the denominators of $A_1,A_2$ cancel the
product of the affine coordinates, leaving the factor $(3\lambda)^{-2}$,
and the logarithmic change of variables has determinant of absolute
value $3^4$. Replacing $A_2-1$ by $1-(A_1 A_2)^3$ in the residue contributes
a Jacobian factor $-3$ on the intersection. Eliminating $r$ divides
by $\partial A_1/\partial\log r=-3$. Thus after a choice of sign the
form $\omega=81(3\lambda)^2\eta$ on the cycle is the residue of
the first four logarithmic differentials divided by $1-wG$. This
normalization is algebraic and single valued on the $\lambda$-curve.
It descends to the resolution, since the invariant form descends on
the free locus and the quotient is Gorenstein with crepant resolution.
In particular $\omega$ at $\lambda_*$ is defined over $k$.

The polarized family and normalized form descend to the $w$-curve
over $k$. For a primitive sixth root $\zeta$ choose $\alpha^3=\zeta$.
Over $\lambda\mapsto\zeta\lambda$ multiply the first triple of
coordinates by $(\alpha\zeta^{-2},\alpha,\alpha)$ and fix the second.
The equations acquire factors $\zeta,1$ and the ambient determinant
is $\zeta^{-1}$. Thus the factor $\zeta^{-2}$ on $\eta$ cancels
the change of $\lambda^2$. This map commutes with $G_{81}$ and
its sixth power scales the first triple by $\zeta^2$, an element
of $G_{81}$. That element fixes every invariant cluster. We obtain
a cyclic descent datum on the resolution. Tensoring the six
transforms of a relatively ample bundle gives a linearized
polarization, so descent along the finite \'etale cover is effective.
We continue to compute on the cover.

The expression for $G$ agrees with that of Section~\ref{sec:mellin} with
$\boldsymbol d=(3,3)$. In particular the level is compact and smooth
for $L=-\log w>\log729$. Orient the cycle so its period is $V'(L)$
by coarea. Averaging over $G_{81}$ gives a rational invariant cycle
$\gamma$ with the same period. Equivalently, push the positive
cycle along the quotient on the free torus and view its image on
the resolution. The period is unchanged by the pullback formula.
These cycles vary locally by isotopy.

\begin{lemma}\label{lem:bicubic-period}
There are rational cycles with $\omega$-periods
$-9(2\pi i)^2 y_1$ and $-9(2\pi i)^3 f$.
They span the isotropic plane of periods with at most one logarithm.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:mellin} with $D=9$, $B=729$. The constant and
linear terms in $h$ of \eqref{eq:fr} are $f$ and $y_1$, since the
logarithmic derivative of the coefficient of $w^{n+h}$ at $h=0$
is $6(H_{3n}-H_n)$. A positive loop at $\lambda=\infty$ gives six
turns about $w=0$, so the normalized logarithm on cycles is
$N=(\log T)/6$. The cycles $N^2\gamma$ and $N^3\gamma$ give the
claim by \eqref{eq:mellin-periods}.
\end{proof}

\subsection{The projection to the extreme plane}

\begin{proof}[Proof of Theorem~\ref{thm:bicubic}]
The rank statement is \cite[Theorem 5.13]{ChenScheidegger}.
The ratio in Lemma~\ref{lem:bicubic-period} is $t$. Saturating the
rational plane in integral homology modulo torsion gives a primitive
Lagrangian lattice, whose basis extends to a symplectic basis by
unimodularity. Changing basis in the plane acts on $t$ by an
invertible rational fractional linear transformation. An adapted basis
preserving the invariant line acts by a rational affine transformation.

Write $\theta=w\,d/dw$. The ratios $a_{n+1}/a_n$ approach $729$ from below. Thus
$a_n/729^n\le4/81$ for $n\ge1$, and $6(H_{3n}-H_n)<6\log3<7$.
At $|729w_*|=1/8$, geometric series give, with $P=4/567$, $Q_0=32/3969$,
\[
 |f-1|\le P,\quad |g|\le7P,\quad
 |\theta f|\le Q_0,\quad |\theta g|\le7Q_0.
\]
In particular $|g/f|\le28/563$ and
$|\theta(g/f)|\le7Q_0/(1-P)^2<0.058$. On the upper branch
$\Re t=1/2$, $\Im t>0$ and $\theta t\ne0$.
Turning $\lambda$ from $\sqrt2$ to $i\sqrt2$ through a positive right
angle gives argument $-3\pi$ in $w$, hence a shift by $-2$ from the
upper branch. Nonreality and the derivative are unchanged.
The shift adds a multiple of
$2\pi i f$ to $y_1$, preserving the asserted independence.
The two rational cycles therefore restrict to independent linear
functionals on $U=L_X\cap H^3(X,\Q)$, since a dependence over
$\Q$ would make the ratio real.

\smallskip\noindent\emph{The connected dyadic image.}
We give a two-prime proof. By \cite[Propositions~5.8 and 5.11,
Theorem~5.13, Lemmas~6.1--6.2 and the proof of Lemma~6.5]{ChenScheidegger}
the extreme plane is identified
with $H^3(W,\Q)^\Gamma$ on their smooth threefold $W$. The identification
of $H^3(X)$ with $H^3(W)^{G_{27}}$ is by an algebraic correspondence.
The $\Gamma$-invariant plane lies in the latter space, and its
averaging projector is Galois invariant since the group is stable by
conjugation. We compute first on $H^3_{\text{\'et}}
(W_{\overline{\Q}},\Q_2)^\Gamma$ over $\Q$. By compatibility of the
correspondence with comparison, this representation identifies with
$U_2=U\otimes\Q_2$ after a finite extension defining the correspondence.
The nondegenerate alternating pairing on the invariant plane identifies its
determinant with $\Q_2(-3)$. Thus geometric Frobenius at a good
prime $p>3$ has determinant $p^3$. Formula (46) and the table on
p.~40 of \cite{ChenScheidegger} give traces $a_5=3$ and $a_{13}=20$.
Appendix~\ref{sec:checks} reproduces both counts.

The characteristic discriminants are
\[
 3^2-4\cdot 5^3=-491,\qquad 20^2-4\cdot13^3=-8388=-4\cdot2097.
\]
After removing squares the odd units are $5$ and $7$ modulo $8$.
Both are nonsquares in $\Q_2$ and their quotient is a nonsquare.
The two Frobenius elements therefore have eigenlines with distinct
quadratic fields of definition. Indeed each eigenline is defined
over the splitting field and a vector spanning it recovers the
eigenvalue by a coordinate ratio. Neither eigenvalue ratio $\xi$
is a root of unity, since then
$a_p^2/p^3=2+\xi+\xi^{-1}$ would be a rational algebraic integer.
Thus passing to positive powers in the identity component preserves
the eigenlines.

A proper connected projective image in $\mathrm{PGL}_2$ would have
Lie algebra of dimension at most two, hence solvable. Its connected
linear preimage is also solvable, so Lie--Kolchin over
$\overline{\Q}_2$ would give a common eigenline for these powers.
Their fields of definition preclude this. The projective image is
therefore full. Taking brackets lifts $\mathfrak{pgl}_2$ to
$\mathfrak{sl}_2$ in the linear image, so the connected algebraic
image contains $\mathrm{SL}_2$. Finite extension does not change
the connected image, since the subgroup has finite index.
Transport by the correspondence therefore gives the required
$\mathrm{SL}(U_2)$ on the extreme plane of $X$.

\smallskip\noindent\emph{Projection of the orbit.}
Apply Hypothesis~\ref{hyp:orbit} to $H^3(X)$ and the Tate line.
We use the full cohomology group and a Tate object, so the sum
has the required presentation \cite[\S8.1]{Orbit}.
Preservation of $U$ is a rational block condition which holds
over $\Q_2$, hence holds for the rational group of the hypothesis.
Its derived group fixes the Tate line and projects onto
$\mathrm{SL}(U)$ after scalar extension, since the projection contains
$\mathrm{SL}_2$ over $\Q_2$ and commutators have determinant one. The orbit of the volume column in $U_{\C}$ thus
fills $U_{\C}\setminus\{0\}$. Evaluation on our two cycles has
Zariski dense image in $\C^2$. A polynomial relation over $k(2\pi i)$
between these periods would persist on that image by the orbit
hypothesis, after clearing denominators and using the fixed Tate entry.
It must be the zero relation. Lemma~\ref{lem:bicubic-period} now
gives the asserted independence and transcendence.
\end{proof}

\paragraph{Which bases does the example exclude?}
Under Hypothesis~\ref{hyp:orbit} the full projective column cannot be
algebraic in any rational basis, since otherwise the ratio in
Theorem~\ref{thm:bicubic} would be algebraic. For a half-basis at a
single lift, adaptation matters. With $V=U\oplus U^\perp$, take a
nonzero rational row on each summand, extended by zero on the other.
They span a Lagrangian. In its integral saturation use a primitive row
annihilating $U$ as numerator, complete to a basis and then to a
symplectic basis. The ratio at the point is zero. Its derivative is
nonzero, since the variation of the line modulo itself is a nonzero
$H^{2,1}$ direction by the calculation of $\theta t$. A rational
row on $U^\perp$ killing this line would also kill its conjugate
and hence be zero.

Even an arbitrary single half-basis cannot work on \emph{all} marked
lifts obtained by winding. For its plane $A$ of cycles the Pl\"ucker
coordinates of $T^n A$ are polynomials in $n$, since $T$ is unipotent.
Their leading vector gives a limit in the Grassmannian as $n\to\infty$.
Applying $T$ just shifts the sequence by one, so the limit is
$T$-invariant, hence $\ker N^2$ by the single Jordan block. The
opposite convention $T^{-n}$ gives the same plane.
Invertibility of restriction to $U^\vee$ and nonvanishing of the
two-period Wronskian are open conditions on planes, both holding
at that limit. Thus for large $n$ the two rows restrict independently
to $U$ and the ratio is a local coordinate. A nonzero rational row on
$U$ cannot annihilate the volume line, by conjugation. The same orbit
proof gives transcendence on those lifts, all over $w_*$.

\subsection{Enlarging the coefficient field}

Let $K_{\le 2,\log}$ be generated over $k$ by all logarithms of nonzero
algebraic numbers and all comparison entries of $H^1$ and $H^2$ of
smooth projective varieties over $k$, in rational Betti and algebraic
de Rham bases. This includes the periods of abelian varieties and K3
surfaces. For abelian varieties all higher cohomology is generated
by $H^1$ under cup product.

\begin{corollary}\label{cor:bicubic-log}
Allow Hypothesis~\ref{hyp:orbit} for the above system enlarged by
finitely many such cohomology groups and finitely many
$H^1(\mathbf G_m,\{1,\alpha\})$, $\alpha\in k^\times$, $\alpha\ne1$.
Then $f(w_*)$ and $g(w_*)$ are algebraically independent over
$K_{\le 2,\log}$, and $t(w_*)$ is transcendental over this field.
\end{corollary}

\begin{proof}
Any relation involves finitely many additional systems, which we take
over a common number field. The path integral of $dx/x$ from $1$ to
$\alpha$ gives a chosen logarithm up to multiples of $2\pi i$.
These pairs have smooth divisors, so they enter directly into the
presentation. Let $A_j$ denote the separate dyadic realizations of the
additional systems, including the Tate line. Let $\mathfrak h$ be the
Lie algebra of the connected joint algebraic image over $\Q_2$, and
write $U_2=U\otimes\Q_2$. Consider the projections
\[
 \mathfrak h \xrightarrow{\ p\ } \bigoplus_j\End(A_j),\qquad
 \mathfrak h \xrightarrow{\ b\ } \mathfrak{pgl}(U_2)
                         \simeq \mathfrak{sl}(U_2).
\]
Both maps are Galois equivariant for conjugation, since the connected
component is normal. Finite extensions preserve the connected image. The second is onto by the two-prime argument.
If $b(\ker p)=0$, then $\mathfrak{sl}(U_2)$ would be a Galois quotient
of the subspace $p(\mathfrak h)$ of the displayed direct sum.

To rule this out, restrict to a place over $2$ after a finite extension
and tensor with $\mathbf C_2$. The twists $\mathbf C_2(m)$ are
pairwise nonisomorphic simple semilinear representations by Tate--Sen.
By Hodge--Tate comparison, the only twists in an $H^i$ block for
$i=1,2$ have $-i\le m\le0$
\cite[Theorems 2.2.3 and 2.2.7]{BrinonConrad}. Each relative block
is an extension of $\Q_2(-1)$ by $\Q_2(0)$ by the long exact sequence.
Thus every composition factor of $\bigoplus_j\End(A_j)$ after scalar
extension has $|m|\le2$. On the extreme plane we have
\[
 U_2\otimes\mathbf C_2\simeq\mathbf C_2(0)\oplus\mathbf C_2(-3).
\]
Indeed \cite[Proposition 5.8 and the proof of Lemma 6.5]{ChenScheidegger} realize this
summand by the same averaging projector on the smooth threefold
$W$ in Betti and dyadic cohomology. Enlarge the field to define
the automorphisms. Functorial Hodge--Tate comparison applies to their
average, whose ranks on coherent cohomology are the dimensions of the
extreme Hodge types by base change. Consequently $\mathfrak{sl}(U_2)$
contains twists with $m=\pm3$, contradicting the proposed subquotient.

The nonzero ideal $b(\ker p)$ must be all of $\mathfrak{sl}(U_2)$.
Taking brackets removes scalar parts, so the connected kernel fixing
every additional block acts on $U_2$ through a group containing
$\mathrm{SL}(U_2)$. The joint group and the kernel conditions are defined
in the rational Betti marking by Hypothesis~\ref{hyp:orbit}, so the
same holds over $\C$. Repeating the orbit argument with the extra
entries fixed gives independence of $f(w_*),y_1(w_*)$ over
$K_{\le 2,\log}$. Subtracting $f(w_*)\log w_*$ from the second
coordinate preserves independence since $w_*\in k^\times$.
\end{proof}
\subsection{A fixed-line test for the two periods}\label{sec:fixedline}

The algebraic correspondence and averaging projector present $U$
in all three realizations \cite[\S8.1]{Orbit}. In particular
$\omega\in U_{\dR}$ by comparison. Write $T=\Q(-1)$.

\begin{proposition}\label{prop:row}
The independence in Theorem~\ref{thm:bicubic} follows from the following case of
\cite[Corollary~7.2]{Orbit} on finite sums of
$\operatorname{Sym}^d U\otimes T^{\otimes j}$, $d,j\ge0$.
Assume that an integral Betti row whose dyadic translates span
the dual after every finite extension annihilates no inverse
comparison image of a nonzero algebraic de Rham vector.
\end{proposition}
\begin{proof}
This avoids descent of the whole group and the treatment of
nonspanning rows in \cite[Theorem~7.3]{Orbit}. Let $a,b$ be the
restrictions of the two period rows. For each
bidegree $(d,j)$ use $d+1$ copies of the corresponding summand.
On these copies take in turn the rows $a^i b^{d-i}$, $0\le i\le d$,
tensored with the same Tate coordinate. Their concatenation over all
bidegrees in a finite set gives one row $e$. Normalize the de Rham Tate generator
to give inverse period $2\pi i$ on the Tate row. Clear denominators
in $e$ by one common multiplier.

Over $\overline{\Q}_2$ each summand is irreducible under the
arithmetic image by the $\mathrm{SL}_2$ calculation. Different $d$
give different dimensions. For equal $d$ and different $j$ the
determinants differ by a nonzero power of the cyclotomic character,
still of infinite order after any finite extension. The translates
of $e$ span the entire dual, even after any finite field extension. Indeed a proper span in this semisimple
sum would be killed by a nonzero equivariant projection to a simple
constituent. By Schur's lemma this would give a linear dependence
among the monomial rows for one bidegree. They form a basis.

A polynomial relation on the two raw periods over $k(2\pi i)$ gives,
after clearing denominators, a nonzero polynomial with coefficients
in $k$ in these periods and $2\pi i$. Group terms by total period
degree $d$ and Tate degree $j$. Put the corresponding coefficients
times $\omega^d\otimes\tau^j$ in the copies above, where $\tau$ is
the chosen de Rham Tate generator. The resulting nonzero algebraic
vector contradicts the fixed-line test for $e$. The powers of
$2\pi i$ in Lemma~\ref{lem:bicubic-period} are units in the base field.
\end{proof}

\subsection{Point comparison and the endomorphisms of one fiber}
\label{sec:fixation}

There is also a Hodge-theoretic route. Put $V=H^3(X,\Q)$ and
$K_0=k(2\pi i)$. Let $K_{\rm pure}$ be generated over $K_0$ by
the entries of the comparison matrices on $H^1,H^2$ of smooth
projective varieties over $k$ as in Corollary~\ref{cor:bicubic-log}.

\begin{proposition}\label{prop:alternative}
Assume Hypothesis~\ref{hyp:point} for $X$. Exactly one of the
following holds.
\begin{enumerate}
\item $t(w_*)$ is imaginary quadratic and $f(w_*)$ is transcendental
over $K_0$.
\item $f(w_*)$ and $y_1(w_*)$ are algebraically independent over $K_0$.
\end{enumerate}
In both cases $f(w_*)$ is transcendental over $K_0(t(w_*))$.
The first case is equivalent to $\End_{\rm HS}(U)\ne\Q$.
It is excluded if every integral Hodge endomorphism of $V$ commutes
with the dyadic action after some finite extension \textup{(fixation)}.
In case~2, assuming point comparison for all smooth projective
threefolds over $k$, the same independence holds over $K_{\rm pure}$.
In case~2 the full comparison matrix of $U$ has transcendence degree
three over $K_0$, and over $K_{\rm pure}$ under the enlarged assumption.
\end{proposition}

\begin{proof}
In the two rational row coordinates the line $H^{3,0}$ has slope
$t(w_*)$, up to interchanging the coordinates. A nonscalar rational
endomorphism preserving this nonreal line gives a nontrivial quadratic
equation for the slope. Conversely an imaginary quadratic slope is
an eigenline slope of a nonscalar rational matrix, which also
preserves the conjugate line. For example, for coordinates $(1,t)$
with $t^2=bt+a$, use the matrix with rows $(0,1)$ and $(a,b)$.

If the commutant is scalar, the connected reductive group $\MT(U)$
has full projective image. Indeed a proper connected reductive
subgroup of $\mathrm{PGL}_2$ over $\C$ is trivial or a torus.
Its connected reductive lift would have commutant of dimension
at least two, and commutants commute with scalar extension.
Thus $\Lie\MT(U)_\C$ contains $\mathfrak{sl}(U_\C)$.

The projection of $\Lie\MT(V)_\C$ onto $\Lie\MT(U)_\C$ is
surjective and respects Hodge types. Lift the root of type $(3,-3)$
in that type. It vanishes on $U^\perp$ because the only first
indices there are $1,2$, and the Hodge projector makes the action
block diagonal. Its conjugate and their bracket give a copy of
$\mathfrak{sl}(U_\C)$ acting only on $U$. Lift each required
element further to the Lie algebra of the joint group with the conjugate threefold.
By Hypothesis~\ref{hyp:point}, $v=c^{-1}\omega$ has derivatives
$-Av$ for these actions $A$. They span $U_\C$. Each derivation
kills $2\pi i$, since the comparison on the cup product is a
nonzero algebraic multiple of $(2\pi i)^3$ in the inverse direction
and $A$ is infinitesimally symplectic. Evaluation on the two rows
is invertible. Differential rank two over $K_0$ implies algebraic
independence in characteristic zero.

Regardless of the commutant, the infinitesimal Hodge circle on
$V$ is symplectic and acts on $v$ by a nonzero scalar. Its derivation
kills $2\pi i$ and the ratio $t(w_*)$ and moves the nonzero invariant period. This proves
the assertion over $K_0(t(w_*))$. Finally a Hodge endomorphism of $U$
extends by zero on $U^\perp$. Clear denominators and apply fixation.
It then commutes on $U_2$ with the connected dyadic image, hence
with $\mathrm{SL}(U_2)$. It is scalar.

For the enlarged field fix finitely many connected coefficient varieties $Y_i$
and an elliptic curve $E$ over $k$. Use a smooth three-dimensional
complete intersection in $X\times E\times\prod_iY_i$. By weak
Lefschetz and K\"unneth its $H^3$ contains, with compatible maps,
\[
 V,\quad H^1(E)(-1),\quad H^1(Y_i)(-1),\quad
 H^2(Y_i)\otimes H^1(E).
\]
The twists use an algebraic divisor class on $X$. In the joint
Mumford--Tate group of the original factors together with $T$, the
same type-$(3,-3)$ lift kills every coefficient factor since its
first indices have width at most two. Its conjugate and bracket
do likewise.

The action just constructed restricts to the displayed sum and
lifts from its Mumford--Tate Lie algebra to that of the threefold
and its conjugate. Differentiate the comparison squares of the
inclusions. The derivations kill the Tate entry by the pairing on
$V$, then the $H^1(E)$ and $H^1(Y_i)$ comparisons by untwisting,
and finally those on $H^2(Y_i)$ by the tensor product rule. This
gives rank two over the field generated by this finite list in
case~2. Every relation involves only finitely many such entries.

Finally, in either version of case~2, take $U$ in each realization
as the inverse image of the $\Gamma$-invariants under the correspondence
$H^3(X)\to H^3(W)^{G_{27}}$. This defines the de Rham subspace
over $k$. For the inverse comparison matrices and the inclusion
matrices we have
\[
 P_V i_{\dR}=i_B P_U,\qquad D(P_U)=-A|_U P_U .
\]
Indeed both inclusions are constant for $D$, so the second identity
follows by differentiating the first and using injectivity of $i_B$.
These derivatives have rank three as $A|_U$
$k^\times(2\pi i)^3$ by the alternating pairing. This gives equality
with the upper bound three, again passing through finite lists.
\end{proof}

\paragraph{The size of a possible exception.}
Without any comparison hypothesis, if $t(w_*)$ is imaginary quadratic,
the leading coefficient of its primitive integral minimal polynomial,
chosen positive, exceeds $10^{100}/4$. Indeed on the upper branch
\[
 \mu=(\Im t(w_*))^2
 =\left(\frac{\log5832-g(w_*)/f(w_*)}{2\pi}\right)^2,\qquad
 t(w_*)^2-t(w_*)+\tfrac14+\mu=0 .
\]
The reduced denominator of a rational $\mu$ must divide four times
that leading coefficient. The rational enclosure in
Appendix~\ref{sec:checks} excludes all denominators through $10^{100}$.
Integral shifts preserve the leading coefficient and primitivity.
This gives no exclusion at unbounded height.

\subsection{A single arithmetic test for fixation}\label{sec:shear}

We adapt the squaring and transport argument of \cite[\S15.2, proof of Theorem~15.3]{EZP}
to the endomorphisms in Proposition~\ref{prop:alternative}. For each
putative moved endomorphism a single shear at each scale suffices.
The two transport assertions and the rules for flags and restriction
are hypotheses in this reduction.

\begin{proposition}\label{prop:fixation}
Assume \cite[Theorem~H.1(1)--(2)]{Adelic} simultaneously for the
constant arc and shear tests below. Assume also the bounded-frame
flag rule and the compatibility of the direct sum with contractive,
integrally equivariant restriction to a common digit band
\cite[\S E1, Theorem~E.6, \S G9 and \S G10a, Lemma~G.13]{Adelic}.
Then fixation holds for $V$.
\end{proposition}

\begin{proof}
Use the polarized integral variation $\mathcal V$ of the resolved
family on the $\lambda$-line punctured at $0,\infty$ and the sixth
roots of unity. Take the weight-zero block
\[
 \mathcal B_\lambda=\operatorname{Hom}(\mathcal V_{\lambda_*},
                                     \mathcal V_\lambda)
\]
with constant source and varying target, of rank $16$ on the free
integral lattices. Add a constant block $\Z(0)$ on the same grid
with range containing $[-3,3]$. There are no other wires. The spread
base is a point. Take $\lambda_*$ as both auxiliary section and
ordinary arc center. At this section the arithmetic action is
$A\mapsto\rho(\sigma)A\rho(\sigma)^{-1}$, where $\rho$ is the
dyadic representation of the fiber. In particular the identity is
arithmetic at every level. The identity and trace are integral Hodge
generators in the block and its dual.

Indeed, along the parameter curve geometric monodromy acts by
$A\mapsto MA$ since the source stays constant. Its representation
on $\mathcal V_\C$ is semisimple \cite[(4.2.5)--(4.2.6)]{DeligneH}.
The single unipotent block at infinity from
Lemma~\ref{lem:bicubic-period} rules out a nontrivial direct sum.
Burnside's theorem therefore gives the full complex matrix span,
hence the full rational span by scalar extension. Translates of the
identity give the matrices $M$, and translates of trace are
$A\mapsto\operatorname{tr}(M^{-1}A)$. The trace pairing is perfect.
Choose once and for all sixteen loops for each span whose translates
form a rational basis. This verifies
the generation requirement of \cite[\S H1a]{Adelic} at every scale.

Fix a number field $L$ defining the family, punctures, section and
fiber identification, with a chosen embedding into $\C$. Use the
dyadic local system modulo torsion, identified with the completed
Betti lattice by comparison.
Enlarge $L$ so the action on $\mathcal B_{\lambda_*}$ is trivial
modulo four. If an element $h$ of this Galois image moves an integral
Hodge vector $v_0$, squaring increases the minimum valuation of the
difference by one, since
\[
 (h^2-I)v_0=2\big(I+(h-I)/2\big)(h-I)v_0
\]
and the middle factor is invertible over $\Z_2$. Let $K$ tend to
infinity along a fixed nonprincipal ultrafilter on the positive
integers. Put $\ell=\lfloor\epsilon\log_2 K\rfloor$, $0<32\epsilon<1$,
and $q=2^\ell$. If the initial minimum valuation is $m$, the power
$h_K=h^{2^{\ell-m}}$ gives minimum valuation $\ell$ for $\ell\ge m$.

\paragraph{The two packets of embeddings.}
Fix one integral Betti basis and a geometric embedding extending
the chosen embedding of $L$. Via comparison interpret $v_0\bmod q^2$
as a mark in the finite \'etale fiber. At each scale take a finite
normal extension of $\Q$ containing $L$ and splitting the level
system at the section. Read every translate in the same complex
Betti basis above the fixed embedding of $L$. The reference packet
sends the mark to $h_Kv_0\bmod q^2$ and the comparison packet fixes
the mark. The underlying complex flags stay fixed in these coordinates.
Each packet has absolute mass at least
\[
 \delta=[L:\Q]^{-1}q^{-32},
\]
since the orbit of a single mark has at most $(q^2)^{16}$ elements.
Both real copies use this same mark.

Prescribe the single test $(s,y)\mapsto(s,y+sv_0)$ transported with
the mark on both copies, before making the choices in the transport
theorem. Use the constant arc at the smooth point, band
$[-\ell,\ell-1]$ and radius $e^{-K}$. Inertia is trivial, the arc
has zero coefficient height and the base height is bounded. Thus
$1+\log K+O(1)=o(\delta K)$, as required by
\cite[\S\S H1b--H1c, (H1)]{Adelic}.

\paragraph{Zero displacement.}
The assumed transport theorem selects embeddings, thermal data,
grids and phases in the packets giving equal limiting squared
displacements in signal units and, for the same selections, a
reference lower bound of
\[
                  2\lim\frac{H(gE\mid E)}{\log K}.
\]
Here $g$ is the transported shear and entropy uses natural logarithms.
In the comparison packet the shear has the fixed integral lift
defined by $v_0$. It preserves both Hodge flags on the direct sum because
$v_0$ is Hodge. In fixed Hodge-orthonormal frames the shear, the
changes of frame and their inverses are bounded independently of
$K$. The assumed flag rule gives zero limiting displacement before
restriction. On the common grid the two block states together are
the restriction of the direct-sum assignment. Contractivity and
integral equivariance thus give zero on the band as well. Compare
the compact smooth patch in \cite[\S H5, proof of Proposition~H.10]{Adelic}.
No bounded lift is needed in the reference packet.

\paragraph{A positive lower bound.}
Multiplication by $q$ identifies each uniform label in
$q^{-1}\Z/q\Z$ with a residue modulo $q^2$. The reading $E$ takes
the upper $\ell$ bits of every label. The minus sign in the imaginary dual coordinates commutes with
the doubled real shear. The label action is inverse transpose, so $gE(x)=E(g^{\mathsf t}x)$
\cite[\S E1 and \S G1]{Adelic}. In each copy the scalar read before
taking upper bits is $x_0+w^{\mathsf t}z$, where $w$ is the
transported column and $z$ the vector of block labels.

In the reference packet some coordinate $j$ of the transported
mark equals $v_{0,j}+2^\ell u$ modulo $2^{2\ell}$ with $u$ odd.
Condition on all bits in \emph{both} copies except the lower
$\ell$ bits $d$ of $z_j$ in the first copy. This fixes $E$ and
leaves $d$ uniform modulo $q$. The upper scalar digits there are
\[
 C+ud+\left\lfloor(a+v_{0,j}d)/2^\ell\right\rfloor
                         \pmod{2^\ell}
\]
for fixed integers $C,a$ under this conditioning. Even for negative
$v_{0,j}$ the argument of the floor ranges over an interval of
length $|v_{0,j}|(q-1)/q$, so there are at most $1+|v_{0,j}|$
carries. For each carry, odd $u$ gives at most one preimage of each
output. Every conditional atom therefore has mass at most
$(1+\max_j |v_{0,j}|)/q$. Removing the extra conditioning and
retaining the whole transformed reading gives
\[
 H(gE\mid E)\ \ge\ \ell\log 2-O_{v_0}(1).
\]
Thus the common limiting squared displacement is at least
$2\epsilon>0$, contradicting the comparison packet. The field $L$
was chosen before $v_0$, so the conclusion holds for all integral
Hodge endomorphisms over the same extension.
\end{proof}

\subsection{Adding surface pairs and iterated integrals}

The coefficient argument has a further extension. We use the
separation method of \cite[Lemmas~3.1--3.2 and 5.1--5.2]{Volumes}.
See also \cite[\S7]{WP} for iterated integrals in the quintic case.
Let $K_*$ be the algebraic closure in $\C$ of $K_{\le 2,\log}$
with the following numbers adjoined.
\begin{itemize}
\item All comparison entries of $H^j(Y,D)$ for smooth
quasi-projective $Y/k$ of dimension at most two and a strict
normal crossings divisor $D$, possibly empty.
\item All finite iterated integrals of regular algebraic one-forms defined over $k$
on smooth affine curves over $k$, on piecewise smooth paths with
ordinary algebraic endpoints.
\end{itemize}

\begin{corollary}\label{cor:paths}
Assume the joint orbit assertion of Hypothesis~\ref{hyp:orbit}
extended to every finite list of the preceding relative groups
and the path and curve groups in the proof. Then $f(w_*)$ and
$g(w_*)$ are algebraically independent over $K_*$ and $t(w_*)$
is transcendental over $K_*$.
\end{corollary}
\begin{proof}
For the relative groups the Hodge--Tate twists lie in $[-2,0]$.
Indeed compactify a smooth open variety with normal crossings
boundary. In the Gysin spectral sequence a codimension-$a$ stratum
contributes a twist $(-a)$ of cohomology of a smooth projective
variety of dimension at most $2-a$. The alternating complex for
$D$ uses no further twists. This gives the same bound for
composition factors as in Corollary~\ref{cor:bicubic-log}.

For distinct endpoints $a,b$ on a curve $C$, take the path group
$H^r(C^r,D_r)$ of length $r\ge1$, with faces
\[
                   x_1=a,\qquad x_i=x_{i+1},\qquad x_r=b .
\]
The faces cannot all meet and each proper intersecting collection
has independent equations. The product of the forms pairs with the
ordered simplex to give the integral, since it restricts to zero
on the faces. For equal endpoints append a path to another algebraic
point and return along its inverse. Concatenation and cancellation
of backtracking express the integral using distinct endpoints.
The complex of intersections filters this path group with graded
pieces subquotients of tensor products of $H^0(C),H^1(C)$ by
affineness and K\"unneth. Include both curve groups for each curve.

In the joint dyadic Lie algebra take the kernel fixing all
coefficient groups except the path groups. It maps onto
$\mathfrak{sl}(U_2)$ projectively by the argument of
Corollary~\ref{cor:bicubic-log} applied after projecting away the
paths. The projection to the smaller joint image is surjective.
On the paths this kernel acts strictly triangularly, since it
kills the curve groups and hence each graded piece. Sufficiently
many derived algebras kill the path action while still surjecting
onto the perfect algebra $\mathfrak{sl}(U_2)$, with scalar parts
removed. The orbit argument now fixes all the added entries.
A relation over the generated field uses only finitely many entries.
Algebraic extension then preserves transcendence degree.
\end{proof}

% ---- closing ----
\section{The role of monodromy and the limits of the conclusions}
\label{sec:limits}

The finiteness argument uses full symplectic monodromy to obtain a
specific excess of dimensions. Extra endomorphisms can change the
conclusion even on a full deformation space.

\begin{proposition}\label{prop:rohde}
There exists a one-dimensional local universal deformation space of
simply connected Calabi--Yau threefolds on which the rank-two locus is
analytically dense and there is no rank-one point.
\end{proposition}
\begin{proof}
Take the case indexed by $5$ in \cite[Proposition 1.6 and Theorem 1.9]{Rohde}.
The Hodge numbers are $(h^{1,1},h^{2,1})=(73,1)$. An automorphism $A$
of order three acts on the holomorphic line by a primitive cube root
of unity $\zeta$. On the conjugate line it acts by $\bar\zeta$.
If $\gamma$ is a nonzero rational charge, $A\gamma$ is a rational
charge independent of it because $A$ has no real eigenvalue on the
extreme plane. Lemma~\ref{lem:density} gives the density assertion.

Here is a direct check of simple connectivity. In
\cite[Theorem~1.2 and Construction~1.4]{Rohde}, let $a$ be one of
the eight isolated fixed points on the K3 surface $S$. In the
equivariant blowups of $S\times E$ the strict transform of
$\{a\}\times E$ is still $E$ and generates the fundamental group.
Indeed the blowups in smooth centers of codimension at least two
preserve $\pi_1$, and $S$ is simply connected. The image of this
curve in the smooth quotient factors through $E/\langle\alpha_E\rangle
\simeq\mathbf P^1$ by Riemann--Hurwitz. The quotient map surjects
on fundamental groups. Base loops at the image of a fixed point,
move their interiors off the branch locus by general position and
lift there. Both ends converge to the unique point above the basepoint
by properness. The quotient thus has trivial fundamental group, and
the final smooth blowdown preserves this property.
\end{proof}

This limits the global suggestion following \cite[Proposition 9.1.1]{Moore}.
Rohde's family has no maximally unipotent limit \cite[discussion after Theorem~2.5]{Rohde}, so it does not test
the local assertion near such a limit.

The rank of $z_1$ and effective height bounds for the exceptional
points remain open here. On the bicubic, a separate question is how
to establish the required arithmetic comparison directly for this
one fiber. Section~\ref{sec:fixation} separates the endomorphism
question from the derivation input.

\appendix
\section{Reproducible enclosures and point counts}\label{sec:checks}

The accompanying Python programs use integer arithmetic and rational
fractions. All reported endpoints are rounded outwards. A separate SageMath
program checks the two finite-field computations. These checks do
not establish transcendence, Hodge decompositions or the comparison
hypotheses.
The five files are in \texttt{anc/} in the source archive. Run the
four standard-library programs with Python~3 and assertions enabled.
Run \texttt{python anc/bicubic\_frobenius.py} with the Python
interpreter of a SageMath~10.9 environment.

\paragraph{Mirror quintic.}
Let $z_m$ be the unique root from Proposition~\ref{prop:real-sequence}.
The program {\small\texttt{quintic\_check.py}} verifies
$a_m<10^{24}z_m<a_m+1$ with the following integers.
\[
\begin{array}{cr}
\toprule
m&a_m\\
\midrule
1&125095199453300964960\\
2&3478539669036020015\\
3&206958071684117404\\
\bottomrule
\end{array}
\]
At the two rational endpoints one tests the sign of
$f(L^2-8m\pi^2)-2Lg+h$, where $L=-\log z$. With $q=3125z$ the
bounds in the proposition give absolute tails for $(f,g,h)$ through
degree $120$ bounded by
$(1,9,81)q^{121}/(25(1-q))$. Reduce logarithms to arguments
$1\le y\le2$ by powers of two. Use $48$ terms of the series for
$2\operatorname{arctanh}((y-1)/(y+1))$ with a geometric remainder.
For $\pi$, use Machin's identity with $32$ terms of each alternating
arctangent and the first omitted term. Each residual enclosure has
width below $10^{-40}$ and distance from zero greater than $10^{-21}$.
The signs are opposite. No individual rank is inferred.

\paragraph{Mirror bicubic.}
Write $\theta=w\,d/dw$. At $w_*=-1/5832$, the program
\texttt{period\_check.py} gives on the upper branch
\begin{align*}
 1.3847877715232914&<\Im t(w_*)<1.3847877715232915,\\
 0.9712771855727978&<2\pi i\,\theta t(w_*)<0.9712771855727979 .
\end{align*}
The real part is $1/2$. With $P=4/567$, $Q_0=32/3969$ and
$q=1/8$, tails of $f$ and $\theta f$ after degree $n=32$ are bounded
by $Pq^n$ and $(nP+Q_0)q^n$. Multiply by seven for $g$ and $\theta g$.
Use $\log 5832=3\log2+6\log3$, the same logarithm series with $64$
terms and Machin's identity with $24$ terms. For each family the program
also compares the coefficients in \eqref{eq:fr} through degree $12$
and order three in $h$ with the differential recurrence and harmonic
sums.

\paragraph{The quadratic exception.}
The independent calculation \texttt{bicubic\_cm.py} encloses $\mu$
from Section~\ref{sec:fixation}. Sum through $n=260$ with absolute
tail bounds $1/(7\cdot8^{260})$ and $1/8^{260}$ respectively for
$f$ and $g$. Enclose the logarithms by $390$ terms of the positive
series for $2\operatorname{arctanh}$ at $1/3,1/2$ with geometric
tails, and $\pi$ by $190$ terms of each alternating series in Machin's
formula. The rational interval has width less than $10^{-230}$.
The program prints two enclosing fractions $a/b<c/d$ and verifies
by integer comparisons that the interval is strictly inside,
$bc-ad=1$ and $b+d>10^{100}$. Every interior rational $p/q$,
$q>0$, then satisfies
\[
              q=b(cq-dp)+d(bp-aq)\ge b+d.
\]
The search for the fractions plays no role in the certificate.

\paragraph{Twisted point counts.}
The program \texttt{bicubic\_frobenius.py} uses the model and generators
of \cite[(35)--(37), \S6 and Appendix~A]{ChenScheidegger}. For a good
prime $p$ let $n_g$ count the fixed points of $g\circ\mathrm{Frob}_p$
on $W$ for $g\in\Gamma$. By their equation (46),
\[
 a_p=1+5p+5p^2+p^3-\frac{1}{24}\sum_{g\in\Gamma} n_g.
\]
The computation gives the following distributions. A superscript in
parentheses denotes multiplicity.
\[
\begin{array}{c l r r r}
\toprule
p& n_g\text{ with multiplicities}&\sum n_g&\text{mean}&a_p\\
\midrule
5&228^{(12)},318^{(12)}&6552&273&3\\
13&2672^{(6)},2724^{(8)},2880^{(1)},3582^{(8)},4752^{(1)}
 &74112&3088&20\\
\bottomrule
\end{array}
\]
Over $E=\mathbf F_{p^{24}}$ close the two generator triples under
multiplication up to projective scalars, obtaining $24$ elements.
For each matrix $M$ on a projective factor, put $\sigma(v)=v^p$
coordinatewise. The program rescales $M$ to $C$ with twisted norm
$C\sigma(C)\cdots\sigma^{23}(C)=1$. It solves $C\sigma(v)=v$ by
linear algebra over $\mathbf F_p$ and checks that a basis of solutions
is an $E$-basis. In that basis the action is ordinary Frobenius,
so projectivizing the solutions gives all geometric fixed points.
For each fixed base point $(a:b)$ multiply the counts of fixed
$x,y$ on the two planes satisfying respectively
\[
 a\sum x_i^3=b\prod x_i,\qquad b\sum y_i^3=-18a\prod y_i.
\]
Summing over the base gives $n_g$. This verifies the finite counts
separately from the geometric input converting them to traces.

\paragraph{Computation and writing.}
Christopher D. Long directed the research. This paper builds on his
unpublished working notes \emph{Arithmetic of Calabi--Yau threefold
attractors} and \emph{Moore's attractor conjectures}. OpenAI Codex
developed arguments, wrote and ran verification programs, generated
most of the manuscript and assisted with independent reviews and
revision. No part of this contribution has been checked and understood
by a human. The comparison statements in \S\ref{sec:inputs} and the
transport and flag assumptions of Proposition~\ref{prop:fixation}
remain hypotheses.
% ---- references ----

\clearpage
\begingroup\small
\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{.54em}
\item[]\hspace*{-\leftmargin}\emph{Where a journal article and an arXiv version are both listed, numbered references follow the arXiv version.}
\bibitem{AGIS} M. Abouzaid, S. Ganatra, H. Iritani and N. Sheridan, \href{https://arxiv.org/abs/1809.02177v3}{The Gamma and Strominger--Yau--Zaslow conjectures: a tropical approach to periods}, \href{https://doi.org/10.2140/gt.2020.24.2547}{Geom. Topol. \textbf{24} (2020), 2547--2602}. arXiv:1809.02177v3.
\bibitem{Andre} Y. Andr\'e,
\href{https://www.numdam.org/item/CM_1992__82_1_1_0.pdf}{Mumford--Tate groups of mixed Hodge structures and the theorem of the fixed part},
\emph{Compos. Math.} \textbf{82} (1992), 1--24.
\bibitem{BKU} G. Baldi, B. Klingler and E. Ullmo,
\href{https://doi.org/10.1007/s00222-023-01226-0}{On the distribution of the Hodge locus},
\emph{Invent. Math.} \textbf{235} (2024), 441--487, \href{https://arxiv.org/abs/2107.08838v4}{arXiv:2107.08838v4}.
\bibitem{Batyrev} V. V. Batyrev, \href{https://arxiv.org/abs/alg-geom/9310003v1}{Dual polyhedra and mirror symmetry for Calabi--Yau hypersurfaces in toric varieties}, \href{https://doi.org/10.1090/jag/1269718}{\emph{J. Algebraic Geom.} \textbf{3} (1994), 493--535}.
\bibitem{BKSZ} K. B\"onisch, A. Klemm, E. Scheidegger and D. Zagier, \href{https://arxiv.org/abs/2203.09426v1}{D-brane masses at special fibres of hypergeometric families of Calabi--Yau threefolds, modular forms, and periods}, \href{https://doi.org/10.1007/s00220-024-05006-6}{\emph{Comm. Math. Phys.} \textbf{405} (2024), 134}.
\bibitem{BravThomas} C. Brav and H. Thomas, \href{https://arxiv.org/abs/1210.0523v1}{Thin monodromy in $\mathrm{Sp}(4)$}, \href{https://doi.org/10.1112/s0010437x13007550}{Compos. Math. \textbf{150} (2014), 333--343}. arXiv:1210.0523v1.
\bibitem{BKR} T. Bridgeland, A. King and M. Reid, \href{https://arxiv.org/abs/math/9908027v2}{The McKay correspondence as an equivalence of derived categories}, \href{https://doi.org/10.1090/s0894-0347-01-00368-x}{\emph{J. Amer. Math. Soc.} \textbf{14} (2001), 535--554}.
\bibitem{BrinonConrad} O. Brinon and B. Conrad,
\href{https://math.stanford.edu/~conrad/papers/notes.pdf}{CMI summer school notes on $p$-adic Hodge theory},
preliminary version, \S2.2.
\bibitem{CdOEvS} P. Candelas, X. de la Ossa, M. Elmi and D. van Straten,
\href{https://doi.org/10.1007/JHEP10(2020)202}{A one parameter family of Calabi--Yau manifolds with attractor points of rank two},
\emph{JHEP} \textbf{10} (2020), 202, \href{https://arxiv.org/abs/1912.06146v1}{arXiv:1912.06146v1}.
\bibitem{CKM} P. Candelas, P. Kuusela and J. McGovern, \href{https://arxiv.org/abs/2104.02718v2}{Attractors with large complex structure for one-parameter families of Calabi--Yau manifolds}, \href{https://doi.org/10.1007/jhep11(2021)032}{\emph{JHEP} \textbf{11} (2021), 032}.
\bibitem{ChenScheidegger} Y. Chen and E. Scheidegger,
\href{https://arxiv.org/abs/2611.30234v1}{Rank-two attractors and modularity for a mirror bicubic},
arXiv:2611.30234v1 (2026).
\bibitem{DeligneRS} P. Deligne,
\href{https://doi.org/10.1007/BFb0061194}{\'Equations diff\'erentielles \`a points singuliers r\'eguliers},
Lecture Notes in Mathematics \textbf{163}, Springer, 1970.
\bibitem{DeligneH} P. Deligne,
\href{https://www.numdam.org/item/PMIHES_1971__40__5_0/}{Th\'eorie de Hodge II},
\emph{Publ. Math. IH\'ES} \textbf{40} (1971), 5--57.
\bibitem{Fu} Y. Fu,
\href{https://arxiv.org/abs/2609.36045v1}{$p$-adic rigidity and supercongruences at rank two attractors},
arXiv:2609.36045v1.
\bibitem{GSSZ} R. Gerkmann, M. Sheng, D. van Straten and K. Zuo,
\href{https://arxiv.org/abs/1006.5334v1}{On the monodromy of the moduli space of Calabi--Yau threefolds coming from eight planes in $\mathbf P^3$},
\href{https://doi.org/10.1007/s00208-012-0779-z}{\emph{Math. Ann.}} \textbf{355} (2013), 187--214, numbering of arXiv:1006.5334v1.
\bibitem{Iritani} H. Iritani, \href{https://arxiv.org/abs/1101.4512v3}{Quantum cohomology and periods}, \href{https://doi.org/10.5802/aif.2798}{Ann. Inst. Fourier (Grenoble) \textbf{61} (2011), 2909--2958}. arXiv:1101.4512v3.
\bibitem{KerrPearlstein} M. Kerr and G. Pearlstein,
\href{https://www.math.wustl.edu/~matkerr/MTboundary.pdf}{Boundary components of Mumford--Tate domains},
\href{https://doi.org/10.1215/00127094-3167059}{\emph{Duke Math. J.} \textbf{165} (2016), 661--721}. See the linked manuscript, \S10, equations (10.2)--(10.4).
\bibitem{Lam} Y. H. J. Lam,
\href{https://arxiv.org/abs/2010.02063v1}{The attractor conjecture for Calabi--Yau variations of Hodge structures},
arXiv:2010.02063v1.
\bibitem{LamTripathy} Y. H. J. Lam and A. Tripathy,
\href{https://doi.org/10.1112/S0010437X24007036}{Attractors are not algebraic},
\emph{Compos. Math.} \textbf{160} (2024), 1073--1100.
\bibitem{LaporteWalcher} G. Laporte and J. Walcher, \href{https://arxiv.org/abs/1206.1787v2}{Monodromy of an inhomogeneous Picard--Fuchs equation}, \href{https://doi.org/10.3842/sigma.2012.056}{\emph{SIGMA} \textbf{8} (2012), 056}.
\bibitem{LL} C. D. Long and A.-A. Le Blanc,
\href{https://hexagonmath.org/pdf/2612.01663v1}{A relative Grothendieck--Andr\'e period theorem for arbitrary mixed Nori motives},
Hexagon 2612.01663v1 (13 December 2026).
\bibitem{Milne} J. S. Milne,
\href{https://www.jmilne.org/math/xnotes/svh.pdf}{Shimura varieties and moduli},
Theorems 4.3, 6.19 and 6.24.
\bibitem{Moore} G. W. Moore,
\href{https://arxiv.org/abs/hep-th/9807087v3}{Arithmetic and attractors},
arXiv:hep-th/9807087v3, \S\S8--9.
\bibitem{Moore2} G. W. Moore,
\href{https://arxiv.org/abs/hep-th/0401049v4}{Les Houches lectures on strings and arithmetic},
arXiv:hep-th/0401049v4.
\bibitem{Adelic} OpenAI,
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026/build/main.tex\#L13781-L13980}{Adelic comparison for tensors and Hodge filtrations},
9 December 2026, revision \texttt{0a7d702ba75d}.
\bibitem{EZP} OpenAI,
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Effective-Zilber-Pink-for-mixed-Shimura-varieties-December-11-2026/build/main.tex\#L2792-L2862}{Effective Zilber--Pink for mixed Shimura varieties},
11 December 2026, revision \texttt{0a7d702ba75d}.
\bibitem{Orbit} OpenAI,
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Monodromy-and-algebraic-relations-among-periods-December-11-2026/build/main.tex\#L3210-L3223}{Monodromy and algebraic relations among periods},
9 December 2026, revision \texttt{0a7d702ba75d}.
\bibitem{Orr} M. Orr, \href{https://arxiv.org/abs/1812.06819v2}{Galois conjugates of special points and special subvarieties in Shimura varieties}, \href{https://doi.org/10.1017/s1474748019000525}{J. Inst. Math. Jussieu \textbf{20} (2021), 1075--1089}. arXiv:1812.06819v2.
\bibitem{PM} S. Pineda Montoya,
\href{https://hexagonmath.org/abs/2612.01356v1}{An algebraic correspondence at the Hulek--Verrill attractor of parameter $-1/7$},
Hexagon 2612.01356v1 (2026), withdrawn by the submitter.
\bibitem{Rohde} J. C. Rohde, \href{https://arxiv.org/abs/0902.4592v2}{Maximal automorphisms of Calabi--Yau manifolds versus maximally unipotent monodromy}, \href{https://doi.org/10.1007/s00229-009-0329-5}{Manuscripta Math. \textbf{131} (2010), 459--474}. arXiv:0902.4592v2.
\bibitem{Volumes} twinheterodox,
\href{https://hexagonmath.org/pdf/2612.01747v1}{The dimension of periods and semialgebraic volumes},
Hexagon 2612.01747v1 (13 December 2026).
\bibitem{Viehweg} E. Viehweg,
\href{https://page.mi.fu-berlin.de/esnault/books/vibuch.pdf}{Quasi-projective moduli for polarized manifolds},
\href{https://doi.org/10.1007/978-3-642-79745-3}{Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol. 30, Springer, 1995}.
\bibitem{WP} P. Wu and Q. Peng,
\href{https://doi.org/10.5281/zenodo.25146212}{2-adic $\mathrm{GSp}_4$ monodromy, algebraic independence of mirror quintic Calabi--Yau periods over curve periods, and explicit Pad\'e bounds},
Zenodo, 13 December 2026.
\bibitem{XW} Y. Xiao and Z. Wu,
\href{https://arxiv.org/abs/2612.04977v1}{Rational Hodge splitting and Galois uniqueness for a Hulek--Verrill threefold},
arXiv:2612.04977v1.
\bibitem{ZY} Y. Zhang and Y. Yang,
\href{https://hexagonmath.org/pdf/2612.01726v1}{A conditional comparison of the Tate and Hodge conjectures} (PDF heading \emph{Period loci, Hodge classes and dyadic monodromy}),
Hexagon 2612.01726v1 (13 December 2026).
\end{thebibliography}
\endgroup
\end{document}